\documentclass[11pt,a4paper]{article}

\usepackage[margin=2.6cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,fancyvrb,enumitem,xcolor}
\usepackage[unicode]{hyperref}
\definecolor{linkblue}{HTML}{2A5189}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt,partopsep=0pt}
\renewcommand{\footnoterule}{\kern-3pt{\color{black!20}\hrule width \textwidth height .4pt}\kern 2.6pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}
\newtheorem*{definition*}{Definition}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}

\makeatletter
\renewcommand{\@makefntext}[1]{\noindent\hangindent=.9em\hangafter=1\color{black!65}%
  \makebox[.9em][l]{\@makefnmark}#1}
\makeatother
\author{\href{https://orcid.org/0009-0004-3750-8729}{Peter Zhang}}
\newcommand{\proofnote}{%
  \begingroup
  \renewcommand{\thefootnote}{\fnsymbol{footnote}}%
  \footnote{%
    Source code and formal proofs are available in the \href{https://github.com/BedrockInstitute/IIR}{IIR repository}.\newline
    The Lean sources are distributed under the \href{https://www.apache.org/licenses/LICENSE-2.0}{Apache License 2.0}.}%
  \endgroup}
\date{First version December 31, 2026 \quad Revised January 3, 2027}

\newcommand{\GI}{\mathsf{GIIR}}
\newcommand{\Acc}{\mathsf{AccAll}}
\newcommand{\WF}{\mathsf{WF}}
\newcommand{\KP}{\mathrm{KP}}
\newcommand{\KPM}{\mathrm{KPM}}
\newcommand{\Th}{\mathcal{T}}
\newcommand{\E}{\mathsf{E}}
\newcommand{\A}{\mathrm{A}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\M}{\mathrm{M}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Id}{\mathsf{Id}}
\newcommand{\sig}{\mathsf{Sig}}
\newcommand{\front}{J_{\mathrm{in}}}

\newcommand{\type}{\operatorname{ot}}
\newcommand{\lex}{\mathrm{lex}}

\newcommand{\code}[1]{\ifcsname proof:#1\endcsname
  \ifhmode\unskip\nobreak\hspace{.28em}\else\leavevmode\fi\csname proof:#1\endcsname
  \else\errmessage{Unknown theorem key #1}\fi}
\newcommand{\proofsource}[3]{%
  \expandafter\def\csname proof:#1\endcsname{%
    \href{https://github.com/BedrockInstitute/IIR/blob/iir-2027-01-03/#2\#L#3}{\textup{\footnotesize[Lean]}}}}
\proofsource{admitset}{IIR/Calibration/FixedTables.lean}{119}
\proofsource{both-programs}{IIR/Results/Theorems.lean}{28}
\proofsource{budget}{IIR/Height/Closure.lean}{101}
\proofsource{cells}{IIR/Quotient/Judgments.lean}{138}
\proofsource{chain}{IIR/Calibration/FixedTables.lean}{86}
\proofsource{check}{IIR/Verification/Horn.lean}{361}
\proofsource{checked}{IIR/Constructors/OrdinaryReduction.lean}{311}
\proofsource{closure}{IIR/Upper/VisibleObjects.lean}{364}
\proofsource{coherent}{IIR/Judgments/Telescopes.lean}{105}
\proofsource{column}{IIR/Interpretation/Certificates.lean}{470}
\proofsource{comparison}{IIR/Spectrum/UnrestrictedHeight.lean}{113}
\proofsource{consistency-loop}{IIR/Results/Comparison.lean}{49}
\proofsource{covered}{IIR/Cuts/Cost.lean}{150}
\proofsource{direct}{IIR/Results/Theorems.lean}{20}
\proofsource{downwards}{IIR/Effective/Search.lean}{44}
\proofsource{edge}{IIR/Rules/ClosedTargets.lean}{241}
\proofsource{exhaust}{IIR/Height/Exhaustion.lean}{34}
\proofsource{expense}{IIR/Cuts/Cost.lean}{119}
\proofsource{first-cell}{IIR/Spectrum/Calibration.lean}{67}
\proofsource{first-gap}{IIR/Layers/Arithmetic.lean}{430}
\proofsource{floor}{IIR/Height/Closure.lean}{72}
\proofsource{formation}{IIR/Graded/Predecessors.lean}{117}
\proofsource{front}{IIR/Spectrum/Calibration.lean}{34}
\proofsource{goodgraph}{IIR/Recursion/Graphs.lean}{305}
\proofsource{graph}{IIR/Recursion/Execution.lean}{341}
\proofsource{hc}{IIR/Ordinals/Supremum.lean}{539}
\proofsource{height}{IIR/Height/NecessaryCosts.lean}{95}
\proofsource{induction}{IIR/Paths/Induction.lean}{306}
\proofsource{issuer}{IIR/Paths/FullOrder.lean}{35}
\proofsource{joint}{IIR/Spectrum/Calibration.lean}{49}
\proofsource{kpm}{IIR/External.lean}{26}
\proofsource{liftBudget}{IIR/AdmissibleModel/ExtraLevels.lean}{200}
\proofsource{local-agreement}{IIR/Upper/Locality.lean}{228}
\proofsource{local-boundary}{IIR/Upper/OffPath.lean}{95}
\proofsource{local-series}{IIR/Upper/Locality.lean}{273}
\proofsource{lower-application}{IIR/Tight/Levels.lean}{768}
\proofsource{lower-challenge}{IIR/Successor/Admissibility.lean}{63}
\proofsource{lower-closure}{IIR/ReflectionData/Products.lean}{505}
\proofsource{lower-cut}{IIR/Search/Admissibility.lean}{61}
\proofsource{lower-empty}{IIR/Sites/EmptyElimination.lean}{97}
\proofsource{lower-ground}{IIR/AdmissibleModel/Readback.lean}{386}
\proofsource{lower-iterate}{IIR/Ordinary/Choices.lean}{443}
\proofsource{lower-main}{IIR/Spectrum/Calibration.lean}{34}
\proofsource{lower-ordinary}{IIR/Ordinary/Admissibility.lean}{344}
\proofsource{lower-paid}{IIR/Widths/EmptyType.lean}{69}
\proofsource{lower-partial}{IIR/Interpretation/Inclusion.lean}{331}
\proofsource{lower-reflect}{IIR/MahloStep/Infinity.lean}{215}
\proofsource{lower-return}{IIR/Interpretation/OrdinalTails.lean}{289}
\proofsource{lower-same}{IIR/Direct/Stages.lean}{75}
\proofsource{lower-sound}{IIR/Beth/Substitution.lean}{23}
\proofsource{lower-tree}{IIR/MahloStep/Operators.lean}{345}
\proofsource{lower-width}{IIR/Ordinary/RelativeTruth.lean}{330}
\proofsource{mahloset}{IIR/Calibration/FixedTables.lean}{161}
\proofsource{marks}{IIR/Marked/Names.lean}{505}
\proofsource{mixed-lex}{IIR/LeastHeight/Worlds.lean}{325}
\proofsource{mixed-next}{IIR/LeastHeight/Worlds.lean}{140}
\proofsource{mixed-rise}{IIR/LeastHeight/Worlds.lean}{199}
\proofsource{optimum}{IIR/Spectrum/MinimalProofs.lean}{144}
\proofsource{order}{IIR/Cuts/Cost.lean}{75}
\proofsource{pack}{IIR/Interpretation/Transfer.lean}{202}
\proofsource{pattern}{IIR/Spectrum/MinimalProofs.lean}{203}
\proofsource{pieces}{IIR/Cuts/Restriction.lean}{63}
\proofsource{placement}{IIR/Paths/AdmissibleTails.lean}{430}
\proofsource{position-upper}{IIR/Height/Projection.lean}{115}
\proofsource{prepare}{IIR/Upper/Uniformity.lean}{286}
\proofsource{primitive}{IIR/Spectrum/Calibration.lean}{104}
\proofsource{proof}{IIR/Upper/FiniteBounds.lean}{176}
\proofsource{rank}{IIR/Paths/Type.lean}{32}
\proofsource{region}{IIR/Spectrum/FiniteCosts.lean}{155}
\proofsource{rows}{IIR/Universal/Address.lean}{205}
\proofsource{sameDomain}{IIR/Calibration/FixedTables.lean}{165}
\proofsource{saving}{IIR/Spectrum/UnrestrictedHeight.lean}{86}
\proofsource{separate-b}{IIR/Interpretation/Transfer.lean}{226}
\proofsource{seven}{IIR/SetTheory/BoundedTruth.lean}{234}
\proofsource{sharedBudget}{IIR/Height/NecessaryCosts.lean}{342}
\proofsource{simultaneous}{IIR/Spectrum/SameDerivation.lean}{38}
\proofsource{singlelaw}{IIR/Calibration/FixedTables.lean}{151}
\proofsource{surface}{IIR/Presentations/Universality.lean}{171}
\proofsource{tails}{IIR/Interpretation/OrdinalTails.lean}{100}
\proofsource{truth}{IIR/Verification/Truth.lean}{395}
\proofsource{uniform}{IIR/Presentations/Universality.lean}{197}
\proofsource{unlabelled}{IIR/Results/Theorems.lean}{33}
\proofsource{unlimited}{IIR/Spectrum/UnrestrictedHeight.lean}{23}
\proofsource{upper-allocation}{IIR/Interpretation/OrdinalTails.lean}{66}
\proofsource{upper-computation}{IIR/UniverseModels/Carriers.lean}{877}
\proofsource{upper-dependencies}{IIR/AdmissibleModel/ExtraLevels.lean}{314}
\proofsource{upper-descent}{IIR/AdmissibleModel/ExtraLevels.lean}{147}
\proofsource{upper-export}{IIR/Upper/Universes.lean}{217}
\proofsource{upper-issue}{IIR/UniverseModels/Carriers.lean}{126}
\proofsource{upper-late}{IIR/AdmissibleModel/Realizers.lean}{27}
\proofsource{upper-lifting}{IIR/AdmissibleModel/ExtraLevels.lean}{130}
\proofsource{upper-machine}{IIR/Upper/NumeralCodes.lean}{212}
\proofsource{upper-mixed}{IIR/AdmissibleModel/ExtraLevels.lean}{207}
\proofsource{upper-requests}{IIR/Upper/Predecessors.lean}{242}
\proofsource{upper-saturation}{IIR/Interpretation/Transfer.lean}{716}
\proofsource{upper-selection}{IIR/AdmissibleModel/Closure.lean}{104}
\proofsource{upper-small}{IIR/AdmissibleModel/Readback.lean}{344}
\proofsource{upper-spread}{IIR/Layers/Cover.lean}{449}
\proofsource{upper-union}{IIR/UniverseModels/Charts.lean}{470}
\proofsource{upwards}{IIR/Effective/Search.lean}{35}
\proofsource{value}{IIR/Cuts/Restriction.lean}{163}
\proofsource{values}{IIR/Layers/Arithmetic.lean}{98}
\proofsource{walk}{IIR/Paths/Linearity.lean}{171}
\proofsource{wfgraph}{IIR/Recursion/Graphs.lean}{226}
\proofsource{whole}{IIR/Results/Theorems.lean}{46}
\proofsource{whole-order}{IIR/Cuts/Cost.lean}{169}
\proofsource{wholecon}{IIR/Results/Theorems.lean}{51}
\proofsource{witness}{IIR/Spectrum/UnrestrictedHeight.lean}{67}
\title{The Proof-Theoretic Strength of General Indexed Induction–Recursion: An Exact Classification by Universe Levels}
\hypersetup{pdftitle={The Proof-Theoretic Strength of General Indexed Induction–Recursion: An Exact Classification by Universe Levels},pdfauthor={Peter Zhang}}
\begin{document}
\maketitle

\begin{abstract}
We prove that general indexed induction--recursion (IIR) with countably
many universes has the same proof-theoretic ordinal as KP extended by
arbitrarily long finite membership chains of recursively Mahlo sets.
We take KP with Infinity and add one axiom for each finite chain
length. We sharpen this result to an exact classification of the finite
fragments of IIR by bounding both the universe height and the number of
distinct effective data levels in a single derivation. A data rule used
in the derivation makes its data level effective if it permits both
branching at that level and an output type in a higher universe.
Each effective level contributes one recursively Mahlo set to the chain.
The correspondence extends to provable well-foundedness, both for the
full theory and for each finite fragment. For any primitive recursive
program defining a binary relation, the type theory proves the relation
well founded if and only if the corresponding set theory does so for
the same program. We also give a local condition under which adding types
to the interpretation preserves the relation on a signature's carrier.
We formalise these results in Lean.\proofnote{}
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose a constructor for well-founded trees can ask for a family of
subtrees and then inspect a value attached to each of them before
deciding what else to ask for. The choice of possible values matters.
If the values are codes for small types, the next request can have
one position for each element of the type just decoded. The tree and
its interpretation must be generated together. We measure the strength
of this principle and determine how it changes when we repeat the
construction in higher universes.

There is a distinction even at a fixed height. The decoder may have a large
output type even though each family of recursive arguments must be
indexed by a type in a universe below the data universe. Conversely,
the indexing type for such a family may lie in the data universe
while the output type lies there too. Neither use has the cost of their combination.
An index type can separate the level of the data from the level of
the branches. Counting all occurrences of a large codomain therefore
gives the wrong measure.

We work in the theory of general indexed
induction--recursion, written $\GI$, with the countable hierarchy of Russell-style
universes indexed in the metatheory as in Kov\'acs~\cite[\S\S 2, 4.2]{K26}.
We specify the ordinary and indexed primitives together in
Section~\ref{sec:calculus}. In particular a signature is itself a term,
its recursive continuation can inspect a whole family of outputs, and the
index of the result may depend on those outputs. The two computation rules for
the generated family hold even at a variable signature.

\paragraph{What is compared.}
For a binary primitive recursive program $q$, write $y\prec_q x$
if $q(y,x)=0$. In type theory we ask for one closed term giving
accessibility at every input. In set theory we ask for a proof that
every progressive subset of the natural numbers is the whole number
domain. Write $\Acc(q)$ and $\WF(q)$ for the two tests.
Both use the very same finite program, including the order of its
arguments. In particular we can compare tests even when the relation is
not linear or is not known to be well founded.

Use $\KP$ with Infinity, and let $\A,\I,\M$ denote respectively
admissible, recursively inaccessible and recursively Mahlo domains.
Each domain is transitive. A word $w$ in these letters represents a
chain linked by membership, read from the inside out.
Let $\Th(w)$ assert the existence of such a chain over $\KP$,
with $\Th(\varepsilon)=\KP$ for the empty word.
Section~\ref{sec:domains} specifies the finite tests for the three
letters and proves their adequacy. Every union of theories below is
external. For each fixed finite length there is a separate assertion.
Witnesses for different lengths need not agree.

A derivation has height at most $h$ if the indices $i$ at its universe
rules are all strictly less than $h$. We include their substitution
rules and all the premises checking declarations and equations. At a
use of the data operations, let $i$ be the level allowed for branching,
$d$ the data level and $j$ the level of the output type. Call $d$
\emph{effective} at this use if $i=d<j$. The operations counted here are
formation of the family, introduction, decoding, data elimination, and
the last two operations' computation rules. We count distinct levels.
Write $J(h,b;q)$ if a single derivation of an inhabitant of $\Acc(q)$
has height at most $h$ and uses at most $b$ effective levels.
The test itself requires $h\ge2$.

\begin{theorem}[Finite universes]\label{thm:joint}
Let $h\ge2$, $b\ge0$ and $a=\min(b,h-1)$. Put
\[
  W(h,b)=
   \begin{cases}
      \varepsilon &(h,b)=(2,0),\\
      \M^a\I^{h-1-a}&\text{otherwise},
   \end{cases}
 \qquad R(h,b)=\bigcup_{n<\omega}\Th(W(h,b)\A^n).
\]
For every $q$,
\[
       J(h,b;q)\quad\Longleftrightarrow\quad R(h,b)\vdash\WF(q).
\]
The equivalence still holds if we require that every effective level
lie in $\{0,\ldots,a-1\}$. It also holds if we bound the height just
at the induction--recursion primitives and their equations, allowing
the other rules of type theory arbitrary finite height.
\code{joint}\code{front}\code{primitive}
\end{theorem}

Read the first few cases as follows. Each entry gives the word
\emph{before} the arbitrary admissible tail. In particular the top left
entry allows as many admissible domains as a finite proof requires.
\[
\begin{array}{c|ccccc}
 h\ \backslash\ b & 0 & 1 & 2 & 3 & 4\\ \hline
 2 & \varepsilon & \M & \M & \M & \M \\
 3 & \I^2 & \M\I & \M^2 & \M^2 & \M^2 \\
 4 & \I^3 & \M\I^2 & \M^2\I & \M^3 & \M^3 \\
 5 & \I^4 & \M\I^3 & \M^2\I^2 & \M^3\I & \M^4
\end{array}
\]
In the second column increasing the height adds a recursively
inaccessible domain above the one recursively Mahlo domain. Allowing
arbitrary height gives precisely the union over $\M\I^n$. The theory with two
recursively Mahlo domains has a strictly greater proof-theoretic
ordinal than this union.
In each row, the first entry from which the word stays constant is $\M^{h-1}$. Repeated use of an effective level adds nothing to the count.

For any of the tests let $o$ denote the supremum of the order types of
the \emph{actual} strict well-orders of $\N$ for which the test succeeds.
Section~\ref{sec:orders} proves the following sharpness statement.
\begin{theorem}[Strict comparison]\label{thm:lex}
Take two feasible pairs $(h,b),(h',b')$ and form $a,a'$ as above.
Then
\[
 o(R(h,b))<o(R(h',b'))\quad\Longleftrightarrow\quad
      (a,h)<_{\lex}(a',h').
\]
Implication between the two tests for all programs is equivalent to
the corresponding non-strict lexicographic inequality.
\code{comparison}
\end{theorem}

The two bounds can be traded against each other. For any positive
integer we construct a well-order for which one extra effective level
saves exactly that many universe levels. Thus a proof of low height and a proof using few
effective levels need not give a proof satisfying both bounds.
This phenomenon already occurs at height two.

\paragraph{Removing the bounds.}
Every proof uses only finitely many levels. Each finite admissible tail
above a given Mahlo chain fits below one more Mahlo domain. Conversely,
already the empty tail suffices to recover each finite Mahlo chain. We
deduce the comparison for the full theory.
\begin{theorem}[Unrestricted theory]\label{thm:whole}
Let $\E=\bigcup_{m\ge1}\Th(\M^m)$. For each $q$,
\[
 \GI\vdash\Acc(q)\quad\Longleftrightarrow\quad
 \E\vdash\WF(q),\qquad
 o(\GI)=o(\E)=\sup_{m\ge1}o(\Th(\M^m)).
\]
Moreover, the identity between the two Boolean constructors has no
closed inhabitant in $\GI$ if and only if $\E$ has no derivation of
the empty sequent.
\code{exhaust}\code{whole}\code{wholecon}
\end{theorem}

The consistency equivalence is proved in the surrounding classical
metatheory. Its proof uses the program constantly zero, whose
predecessor relation has a loop. The restriction to actual well-orders of $\N$
enters only in the ordinal comparison. We do not impose the arithmetic
soundness of all the theories as a hypothesis for the program theorem.

\paragraph{Background.}
The calibration of universes and well-founded trees by admissible
sets goes back in particular to Griffor and Rathjen~\cite{GR94}.
Rathjen analysed recursively Mahlo reflection in set
theory~\cite{R91}. Setzer's Mahlo universe reflects closure into
smaller universes~\cite{S96}. Dybjer and Setzer formalise in type theory
an external variant of the extended predicative Mahlo universe of
explicit mathematics~\cite{DS24}. In later work they give meaning
explanations for Setzer's original construction~\cite{DS26}.
The interpretation of constructive set theory with
inaccessible sets by Takahashi~\cite{T25} gives a related use of
reflection. Our lower bound must produce closed terms of the specified
type from proofs in a classical theory. In particular the use of
classical reasoning in the latter has to be accounted for.

Dybjer and Setzer first gave finite presentations of
induction--recursion~\cite{DS99,DS03} and then extended the construction
to indexed families~\cite{DS06}. They asked how high in the
admissible hierarchy one needs to go to construct a model of their
theory. Setzer~\cite{S08} discusses the associated strength bounds.
The possibility of iterating a definition at independently chosen
universe levels changes this question. We separate the calculation for
the modern calculus from the model question for the historical logical
framework in Section~\ref{sec:verification}. Kov\'acs proves
canonicity for closed terms~\cite{K26}. We determine exactly which
programs give rise to inhabited accessibility types.
\section{The calculus and its finite derivations}\label{sec:calculus}

Here we fix the rules that are relevant to the numerical bounds.
Level parameters range over external natural numbers, and $i\vee j$
means their maximum. In particular there is no object variable ranging
over levels. The system has no cumulativity rule.

\subsection{Contexts and type formers}

We use a category with families. Write $A:U_i$ over $\Gamma$ for a
type of level $i$, $\Gamma.A$ for context extension, and $t:A$ for
a term. Substitutions $\sigma:\Gamma\to\Delta$ compose associatively
with identities, the empty context is terminal, and reindexing of
types and terms is strictly functorial. For the projection $p$ and
last variable $v:A[p]$, extension by $t:A[\sigma]$ satisfies
\[
  p(\sigma,t)\equiv\sigma,\qquad v[(\sigma,t)]\equiv t,\qquad
  (p,v)\equiv\mathrm{id},\qquad
  (\sigma,t)\tau\equiv(\sigma\tau,t[\tau]).
\]
Here $\equiv$ denotes judgemental (definitional) equality. We include typed
congruence and conversion throughout. The universe $U_i:U_{i+1}$ is
stable under substitution. Its terms are the types of level $i$,
including their equality and reindexing.

Dependent products and sums over $A:U_i$ with fibres in $U_j$ lie in
$U_{i\vee j}$. For products, abstraction and application to the last
variable are inverse and stable under reindexing. Under a binder
$\sigma$ acts by $(\sigma p,v)$. Ordinary application follows by
substitution for $v$. Sums have pairing, the two projections and
the judgemental $\eta$-rule for pairs (surjective pairing). The unit type $\mathbf1_i:U_i$ has
a unique term $\star_i$ judgementally. Thus
$\mathsf{Lift}_j(A)=A\times\mathbf1_j$ raises the level to
$i\vee j$ with inverse maps $a\mapsto(a,\star_j)$ and $\pi_1$.

The Boolean type $\mathbf2:U_0$ has constructors $\mathsf t,\mathsf f$
and dependent case analysis at every level with the two computation
equations. For $x,y:A$ the type $\Id_A(x,y)$ lies in $U_i$.
It has reflexivity $r_x$ and based elimination into any
$P(y,e):U_j$ dependent on $y:A$ and $e:\Id_A(x,y)$.
The value at $(x,r_x)$ is judgementally the given method at that
pair. We write $\mathsf{tr}$ for the resulting transport.
We assume no equality reflection rule and add no axioms for uniqueness
of identity proofs or function extensionality. Except for the structural operations,
universes and products, the primitives are constants of iterated
product type. They can be partially applied. All their laws hold
under substitution.

\subsection{A signature is a term}

For $I:U_k$, $O:I\to U_j$ and a branching level $i$ put
\[
  d=i\vee k,\qquad s=(i+1)\vee j\vee k,\qquad
  V_X(r)=\Pi_{u:A}X(r(u))\quad(A:U_i,\ r:A\to I).
\]
The type $G=\sig_i(I,O):U_s$ has three constructors
\[
 \begin{aligned}
 \iota&:\Pi_{z:I} O(z)\to G,\\
 \sigma&:\Pi_{A:U_i}(A\to G)\to G,\\
 \delta&:\Pi_{A:U_i}\Pi_{r:A\to I}(V_O(r)\to G)\to G .
 \end{aligned}
\]
They finish with an index and an output, ask for an ordinary field, or
ask for recursive arguments. For any $Q:G\to U_m$, the eliminator
$R:\Pi_{S:G}Q(S)$ takes methods satisfying the following typing and
computation convention. The method takes the displayed constructor
arguments and one induction hypothesis for each indicated immediate
subsignature, and returns an element of $Q$ at that constructor.
The hypotheses are supplied as a dependent function. The equations are
\[
 \begin{aligned}
 R(\iota(z,o))&\equiv b_\iota(z,o),\\
 R(\sigma(A,C))&\equiv b_\sigma(A,C,\lambda u.\,R(C(u))),\\
 R(\delta(A,r,C))&\equiv b_\delta(A,r,C,\lambda w.\,R(C(w))).
 \end{aligned}
\]
In the last equation $w$ ranges over \emph{all} of $V_O(r)$.
This is stronger as a specification of the method than asking only
about outputs already known to be realisable.

Four folds describe how a signature acts. Fix a prospective carrier
$X:I\to U_d$ and a decoder $e:\Pi_{z:I}X(z)\to O(z)$. For $S:G$
the first two folds give the input type $E_S(z):U_d$ and the output
$F_S(z,x):O(z)$ for $x:E_S(z)$. Fix also a motive
$P:\Pi_{z:I}X(z)\to U_\ell$. The other two folds give the hypotheses
$H_S(z,x):U_{i\vee\ell}$ and an element $M_S(g,z,x)$ of this type
from a section $g:\Pi_{z:I}\Pi_{w:X(z)}P(z,w)$.

At $S=\iota(y,o)$ take $E_S(z)=\mathsf{Lift}_i(\Id_I(y,z))$
and $F_S(z,x)=\mathsf{tr}_O(\pi_1x,o)$. The hypotheses form the unit
type at level $i\vee\ell$ with its canonical element. For
$S=\sigma(A,C)$ the input is $\Sigma_{u:A} E_{C(u)}(z)$.
On $(u,x)$ the other three operations continue with $C(u)$ and $x$.
For $S=\delta(A,r,C)$ write $C_f=C(\lambda u.\, e(r(u),f(u)))$.
The clauses are
\[
 \begin{aligned}
 E_S(z)&\equiv\Sigma_{f:V_X(r)} E_{C_f}(z),\\
 F_S(z,(f,x))&\equiv F_{C_f}(z,x),\\
 H_S(z,(f,x))&\equiv(\Pi_{u:A}P(r(u),f(u)))\times H_{C_f}(z,x),\\
 M_S(g,z,(f,x))&\equiv(\lambda u.\,g(r(u),f(u)),\,M_{C_f}(g,z,x)).
 \end{aligned}
\]
The carrier and decoder stay fixed as we pass to $C_f$. The four
fold motives take values at levels $d+1$, $d\vee j$,
$d\vee((i\vee\ell)+1)$ and $d\vee i\vee\ell$, respectively.
The level of the type of hypotheses itself can be lower than the
level of the motive defining it.

\paragraph{Data.}
At \emph{any} $S:G$ we now have a family $D_S:I\to U_d$ and
a decoder $e_S:\Pi_{z:I}D_S(z)\to O(z)$. Use $X=D_S,e=e_S$ in the
four folds. The constructor is $c_S:\Pi_{z:I} E_S(z)\to D_S(z)$.
Given $P$ as above and a method
$b:\Pi_{z:I}\Pi_{x:E_S(z)} H_S(z,x)\to P(z,c_S(z,x))$, the eliminator
$L$ is a section of $P$. The judgemental laws are
\begin{equation}\label{eq:data}
 \begin{aligned}
 e_S(z,c_S(z,x))&\equiv F_S(z,x),\\
 L(z,c_S(z,x))&\equiv b(z,x,M_S(L,z,x)).
 \end{aligned}
\end{equation}
If $S$ is a variable, the fold on the right may be stuck. The equation
still authorises conversion in a dependent type. Replacing either
equation by an inhabitant of an identity type would require a new
comparison.

Ordinary induction--recursion has a single $O:U_j$ and no index
parameters. Delete $z$ and $r$ in the preceding rules, use $d=i$ and
$s=(i+1)\vee j$, and read $V_X$ as $A\to X$.
At $\iota(o)$ the input is $\mathbf1_i$ and the output is $o$.
This convention matters because specialising the indexed rules to
a unit index would retain an identity proof in the input. We read the indexed signature declaration of
\cite[\S 2.3]{K26} with dependent elimination and three judgemental
equations, following the ordinary presentation in \cite[\S 4.2.8]{K26}.
The data laws at a variable signature come directly from \S2.3 of that paper.
The propositional counterparts constructed there in \S3.3
would not suffice here.

\subsection{The program test}

Take $i=j=0$ and $O=\mathbf1_0$ in the ordinary rules. Write $T=\iota(\star_0)$.
The signature $\sigma(\mathbf2,C)$ with
$C(\mathsf t)\equiv T$ and
$C(\mathsf f)\equiv\delta(\mathbf1_0,\lambda v.\,T)$
defines $N:U_0$. Its two inputs are $(\mathsf t,\star_0)$ and
$(\mathsf f,(\lambda u.\,n,\star_0))$. Evaluating a recursive argument
and its hypothesis at $\star_0$ gives the successor method of natural
number recursion. In particular our choice of $N$ already involves
Boolean elimination returning a signature in $U_1$.

Programs have arity and are built from zero, successor, projections,
composition and primitive recursion. In a recursion the first input
varies. The step receives its predecessor and the preceding answer,
then the remaining inputs. Using the recursor above gives the term
$\widehat q$. Put $I=N$, $O(x)=\mathbf1_0$ and $i=j=k=0$ in the
indexed rules, and define
\begin{equation}\label{eq:program}
 \begin{aligned}
 B_q(x)&=\Sigma_{y:N}\Id_N(\widehat q(y,x),0),\\
 S_q&=\sigma(N,\lambda x.\,\delta(B_q(x),\pi_1,\lambda v.\,\iota(x,\star_0))),\\
 \Acc(q)&=\Pi_{x:N}D_{S_q}(x).
 \end{aligned}
\end{equation}
At numerals the identity type selecting an edge has an inhabitant
exactly when the program returns zero.\code{edge}
The upper bound will also need the interpretation of this test at
\emph{every} natural number in a possibly nonstandard structure.

\subsection{Finite proofs and judgemental equality}

We specify how we take the theory generated by these operations.
A context is a telescope. A displayed derivation records the domain and
codomain on abstraction and application, the intermediate telescope on
composition, and the target telescope and type on a substituted term. Annotations are expressions
in the same language. Our three judgements are
\[
 \Gamma\equiv\Delta,\qquad
 \Gamma\vdash\sigma\equiv\tau:\Delta,\qquad
 \Gamma\vdash t\equiv u:A .
\]
A typing judgement is the diagonal case. Take symmetry, transitivity
with the identical displayed middle expression, change of base and
target along context equalities, and conversion along a type equality.
Extend equal contexts by types proved equal over the left context.
Use typed congruence for each operation with the result stated at the
left annotations. Thus from $\Delta\equiv\Delta'$, $\Delta\vdash
A\equiv A':U_i$, $\Delta\vdash t\equiv u:A$ and
$\Gamma\vdash\sigma\equiv\tau:\Delta$ one obtains
\[
 \Gamma\vdash t[\sigma]_{\Delta,A}\equiv
   u[\tau]_{\Delta',A'}:A[\sigma].
\]
Every use of a constant, including its substitution rule, requires
a derivation that its closed type is formed. Write a primitive
equation as $l\equiv r:A$ after abstracting its parameters.
Each use of the equation comes with three derivations in the empty
context, namely $A:U_m$ for some $m$, $l:A$ and $r:A$.
Both resource counts include all three derivations.
These checks succeed for the whole family of declarations,
at all choices of levels.\code{checked}

A presentation here has total operations on labels for contexts,
substitutions and terms. Its typed partial equivalence relations
satisfy the displayed laws and regularity, including recovery of
the last type from a valid extension.

\begin{lemma}\label{lem:display}
The generated judgements are exactly those with finite proof trees.
Taking the quotient in each typed fibre preserves these judgements.
In particular, for a closed type, inhabitation in all presentations
of the rules is equivalent to the existence of a single displayed
closed term derivable at that type.
\end{lemma}

\begin{proof}
To form the fibres, attach to an expression a proof of its diagonal
judgement. Identify two representatives just when there is a proof
between their expressions. The boundary check is essential here.
Reading an application with its annotations gives the type $B[t]$,
and reading a substitution gives $A[\sigma]$. At the last variable
read the last entry weakened by the projection. Simultaneous induction
on the rules proves that the read type and target are equal to the
declared ones, even when the reading starts in an equal context.
In the variable case decompose equality of extensions. At conversion
compose the equality already obtained with the converting equality.
This also gives uniqueness up to judgemental equality of the type of
each displayed term.\code{coherent}

Consequently we can pick representatives of adjacent fibres and
convert at their common boundary. Typed congruence makes the result
independent of those choices. Each operation and equation descends,
and every equality in the quotient is witnessed by a proof between
representatives. In the other direction one interprets a finite proof
in any system of judgements satisfying the displayed laws by induction.
Applying this to the syntactic presentation itself recovers the finite
proof, including a representative of a closed inhabitant. The same
representative then works in every presentation.
\code{cells}\code{surface}\code{uniform}
\end{proof}

The comparison concerns the equational judgements. It needs no
induction principle over arbitrary displayed models of a quotient
inductive-inductive type. Nor does it identify terms solely because
their annotations erase to the same word.

\paragraph{Measuring a proof.}
We measure checked derivations before quotienting. Both conventions
inspect the premises of each rule, including signature eliminations
inside the type of a data operation.
Record $r$ at each use of the formation rule for $U_r$ or its substitution equation, including
the premises just specified. The condition $r<h$ on this list is
equivalent to checking the height with all displayed annotations
included. Indeed the declarations expose their indices in their types,
and each equation exposes its indices on the two typed sides.
Induction on the proof now gives the equivalence.\code{height}
In particular the case analysis in $N$ forces height at least two
even if the witness term itself uses no case analysis.\code{floor}

For $J(h,b;q)$ take one such term derivation and a list of length
at most $b$ covering every effective level in it. The interpretation
will also need a derivation of $\Acc(q):U_0$. Use one list for both
derivations. Forgetting formation restricts the list to the term proof.
Conversely there is a fixed formation proof at height two with no
effective level. Its branching and output types for numbers and
accessibility are small, and case analysis only builds their signatures
and folds. Adjoining this proof therefore preserves both bounds.
\code{formation}\code{sharedBudget}\code{budget}
Write $\front(h,a;q)$ when we require all effective levels to be
below $a$ and keep the height bound $h$. For $J^*(h,b;q)$ impose
the same common list condition, but apply the height bound only at ordinary and
indexed induction--recursion symbols and equations. At each such use
require $s\vee d<h$, and include the motive level in this maximum
for either eliminator and its equations. The proof of
Theorem~\ref{thm:joint} will go from $J^*$ to the set theory and
from there to $\front$. There is no need to find a level renaming
of the input derivation.
\section{The set theories}\label{sec:domains}

When describing the letters of a word we abbreviate
\emph{recursively Mahlo} to \emph{Mahlo}. Each letter in a word $w$
must test a particular set. For example,
a recursively inaccessible set above a Mahlo set has to contain that
Mahlo set. A replacement of each set by one of the right strength,
made independently, could lose the membership relation.

\subsection{Domains and reflection}

Work in classical first-order logic with membership. Write $x=y$ for
mutual inclusion. Extensionality makes this a congruence, so one can
also work in the extensional quotient. Bounded formulas are built from
membership and nonmembership by conjunction, disjunction and bounded
quantification, with negation given by duality.

Use $\KP$ with extensionality, set induction for every formula with
parameters, pairing, union, Infinity, bounded separation and bounded
collection. It suffices to have a set containing $x,y$ and a set
containing all members of members of $x$. Separation gives the exact
pair and union. For Infinity we ask for a set $u$ satisfying
\[
 \operatorname{Inf}(u)\ \equiv\
 u\ne\varnothing\ \land\ \forall x\in u\,\exists y\in u\ (x\in y).
\]
In $\KP$ this is equivalent to the existence of an inductive set.
Indeed set induction and bounded collection give a table assigning
ordinal bounds to a set and its descendants. Each row $(v,\xi)$ needs a
row $(z,\eta)$ with $\eta<\xi$ for every $z\in v$. To get a new row,
collect and join such tables for the members and bound their labels.
Let $\lambda$ be the least ordinal such that each $x\in u$ has a label
below $\lambda$. Then $\lambda$ is a nonzero limit ordinal. If it were $\xi+1$, a row for $y$ as in the display
would give a label below $\xi$ for $x$.
An inductive set conversely has the displayed property.

For a list $L$ of sentences write
\[
 I_L(d)=\operatorname{Trans}(d)\land
  (\exists u\in d\,\operatorname{Inf}(u))\land\bigwedge_{C\in L} C^d ,
\]
where the superscript restricts all unbounded quantifiers to $d$.
For a bounded matrix $B$ put $T_B(p)=\forall x\,\exists y\,B(y,x,p)$,
allowing $p$ to be a tuple. Add to $\KP$ the universal closures of
\begin{equation}\label{eq:reflect}
 T_B(p)\ \longrightarrow\
   \exists d\,\big(I_L(d)\land p\in d\land T_B^d(p)\big)
         \qquad (L\subseteq_{\rm fin}\KP).
\end{equation}
Here $p\in d$ means that each component belongs to $d$.
This defines $\KPM$.\code{kpm}

In an arbitrary model of $\KP$, call a transitive set $d$ admissible
if its members with the inherited relation satisfy $\KP$. Call it
recursively inaccessible if in addition every element belongs to an
admissible set in $d$. Call it recursively Mahlo if in addition to
admissibility, every $T_B(p)$ true in $d$ reflects to an admissible
member of $d$ containing the parameters. These are $\A,\I,\M$,
respectively. Formula schemes range externally over standard formulas.
Their parameters range over all elements of the given domain.

\subsection{One test for each letter}

\begin{proposition}\label{prop:tests}
There is a list $S$ of seven $\KP$ axioms and a single instance $R$
of \eqref{eq:reflect} with $L=S$ such that in every $\KP$ model
\[
 \begin{aligned}
 \A(d)&\ \longleftrightarrow\ I_S(d),\\
 \I(d)&\ \longleftrightarrow\ I_S(d)\land
                  \forall p\in d\,\exists t\in d\,(p\in t\land I_S(t)),\\
 \M(d)&\ \longleftrightarrow\ I_{S\cup\{R\}}(d).
 \end{aligned}
\]
The last condition is equivalent to transitivity and satisfaction of
$\KPM$ on $d$. All three tests on the right are bounded.
\code{seven}\code{admitset}\code{column}\code{mahloset}
\end{proposition}

\begin{proof}
The issue is to collect witnesses before the general collection scheme
is available. Use tables of \emph{positive} evidence. A table has a
workspace and a set of rows. A lookup row reads a position of a
stack, either its head or a position of its tail. A truth row verifies a
formula on a stack. Atomic rows cite lookups and check membership or
nonmembership. A conjunction cites both subrows, a disjunction one.
A bounded universal cites a subrow on the extended stack for each
member of the set read at the bound, and an existential does so for
one member. All auxiliary records are sought within the workspace or
the row set. In particular the universal rule keeps its original bound
when the workspace grows.

Let $P(e,x,p,Y)$ say that $Y$ contains the two sets of such a checked
table witnessing the instruction $e$ with $x$ pushed on the parameter
stack $p$. Write $U(Y,x,\langle e,p\rangle)$ for the version in
which $Y$ also contains an answer $y$ and the table verifies $e$ on
the stack with $x$ and then $y$ pushed. Use the two bounding axioms,
four separations and one collection. The separations extract the
exact pair, the exact union, the rows of all checked tables packaged
in members of $W$, and the elements $x$ for which
$\exists Y\in W\,P(e,x,p,Y)$. The single collection matrix is tagged
to request either $U$ or a package for
$P(e,x,p,Y)\lor P(f,x,p,Y)$. Its bounds, including those for decoding
the tags, are part of the fixed formula.

Given $W$, two union bounds supply a common workspace and a bound
on all rows. The third separation joins the valid tables. Each
retained row still passes its check. Induct now on a fixed standard
bounded formula. A row for it implies its truth, whatever other rows
there may be. Conversely, truth gives a table. For a true bounded
universal, use the second tag with the same subformula twice to
collect tables for every member of the bound. Join them and add the
universal row. The other steps use only finite extensions.
This argument requires no well-foundedness of the ambient structure.

With a formula and its dual in the second tag, collect packages on
a given set and apply the fourth separation. With the first tag,
collect packages containing the answers and take their union.
Thus all bounded separation and collection instances hold.
Extensionality descends by transitivity. For set induction apply
ambient induction to $x\in d\to C^d(x,p)$, a bounded formula even
when $C$ has unbounded quantifiers. This proves the first equivalence
and hence the second.

For $R$ take the matrix $U$. Code a given $B$ and its parameters as
one pair. By the reading argument $T_B$ implies $T_U$ for that pair.
The reflected domain passes $I_S$, hence is admissible. Transitivity
recovers the parameters there, and reading the rows again gives
the desired $T_B$ inside it. Conversely, full reflection applies to
$U$ itself. This proves the last equivalence.
\code{singlelaw}\code{sameDomain}
\end{proof}

By completeness each fixed implication from the finite tests to a
specified finite fragment is provable in $\KP$. The same domains
and edges therefore witness the word with that fragment. In
particular using all finite lists of $\KPM$ axioms at the $\M$
positions gives the same theory as using the displayed test.
The proof has used neither a general truth predicate in the language
nor an internal sequence of domains.\code{chain}\code{tails}
The technical supplement gives the bounded formulas and treats
internal verification records separately.

\subsection{The sentence for a program}

Let $w$ be an ordinal containing zero, closed under successor, such that
each nonzero member is a successor. Use one set $G_v$ at each node
$v$ of the program, including each occurrence of a repeated subprogram.
On tuples of members of $w$ require existence and uniqueness of a
value in $w$, and impose the equation of the node. The tuple of
inputs and output is encoded by pairing from the right with the output
last. The test concerns only these tuples. Let $\operatorname{Tab}_q(w,G)$ be this
bounded condition including the test on $w$. With $g$ the root graph,
write $y\prec_g x$ for the presence of the tuple $(y,x,0)$ in $g$.
Our sentence is
\[
 \begin{aligned}
 \WF(q)=\forall w,G,X\ \big(&\operatorname{Tab}_q(w,G)\land X\subseteq w\\
 &{}\land\forall x\in w\,((\forall y\in w\,(y\prec_g x\to y\in X))
                                      \to x\in X)\\
 &{}\longrightarrow \forall x\in w\,(x\in X)\big).
 \end{aligned}
\]
Here $G$ denotes a fixed finite tuple of variables.
The graph condition follows the recursion of Section~\ref{sec:calculus},
including the order of inputs to the step. It is absolute for transitive
domains containing the data. These two facts allow us to pass between
interpretations without changing $q$.\code{goodgraph}\code{wfgraph}
\section{How the upper and lower bounds meet}\label{sec:strategy}

Consider height four with a single effective level, used at level one.
For an interpretation one expects, in order,
\[
                  \I,\ \M,\ \I,\ \text{and a last universe}.
\]
For constructing terms we want to use level zero first. The theory in
Theorem~\ref{thm:joint} supplies $\M,\I,\I$ in this order before the
admissible tail. This is enough for either purpose. A Mahlo domain
contains recursively inaccessible domains, so the first interpretation
can insert a domain below $\M$ and leave a spare one above it. In general
a Mahlo domain can fill any prescribed finite gap below it, with the
earlier domains among the parameters. This gives a reason to expect that
we can move the effective levels to the beginning. The proof constructs
a new closed witness there, without moving any of the levels of the old
witness.

Here is the argument, with the easy inclusions on the second line.
\[
\begin{aligned}
  J^*(h,b;q)&\quad\Longrightarrow\quad R(h,b)\vdash\WF(q)
                    \quad\Longrightarrow\quad \front(h,a;q),\\
  \front(h,a;q)&\quad\Longrightarrow\quad J(h,b;q)
                    \quad\Longrightarrow\quad J^*(h,b;q).
\end{aligned}
\]
On the second line take the list $0,\ldots,a-1$, and then forget the
height restriction away from the specified primitives.\code{liftBudget}
The two implications on the first line are proved in Sections
\ref{sec:upper} and~\ref{sec:lower}. Both depend on what happens
\emph{after} a recursive argument has been supplied.

\paragraph{Bounding a construction.}
Interpret a type by a partial equivalence relation on numbers in a
possibly nonstandard model. At level $d$, a code for a data family
should acquire its final interpretation strictly before the construction
of that universe ends. The obstacle is the set of domains of fields
that still have to be interpreted. In a dependent signature, later
domains may first be revealed by decoding earlier subtrees.
There are two ways to know in advance enough to bound them. A strictly
smaller field universe bounds all the domains at once. Alternatively,
if the outputs already have their interpretations, one can try all
related outputs, including ones for which a subtree has yet to be
constructed. Only $i=d<j$ defeats both arguments. In that case we
reflect the assertion that each stage's requests can be met at some
later stage. This assertion can be expressed without referring to the
final decoder. The smaller domain obtained by reflection supplies a
bound even for the requests that are discovered inside it.

\paragraph{Constructing a witness.}
Start with a finite classical proof of well-foundedness. At a free
numerical argument $s$, make an accessibility proof at $s$ the condition
under which reasoning may stop. Work with a putative counterexample to
induction and show that carrying it through the finitely many domain
requirements would force stopping. The interpretation of a sentence
is stable under double negation relative to this stopping condition.
Consequently classical inference is valid even though existential
claims need not supply witnesses at the current point.

Constructing a domain requires a different kind of witness. Given
a family of requests, we must produce one small list of possible
answers. A small list here is a family indexed by a type in the specified
universe. Its index type need not be finite. For an admissible cover of
a specified parameter, the widths
of lists needed can be generated by ordinary trees. To reflect a total
relation, the domain must also supply answers to requests indexed by
the very objects we are generating. We use small addresses whose
decodings include the available lists and their indices. A new address
can ask for a family of previous addresses and make its next request
depend on \emph{their decodings}. This uses exactly the effective case
in the preceding paragraph. A simultaneous collection argument makes
one list work under subsequent substitutions as well.

\paragraph{The last universe.}
At the last data level the height bound leaves no higher level for the output type. The upper bound uses an
external union of interpretations supported by the admissible tail.
The lower bound changes the interpretation of formulas repeatedly
at a fixed level. Each change supplies one more transitive domain.
The length of this process is read off the given finite proof. At
height two without an effective level, both constructions can start
directly with the admissible tail. This accounts for the exceptional
entry in the formula.
\section{The upper bound at each height}\label{sec:upper}

\begin{lemma}\label{upper-bound}
For $h\geq 2$, $b\geq 0$ and every binary primitive recursive program $q$,
\[
 J^*(h,b;q)\ \Longrightarrow\ R(h,b)\vdash\WF(q).
\]
\end{lemma}

We prove this implication directly, including $(2,0)$.\code{upper-mixed}\code{upper-small}
Supplement the term derivation for $J^*(h,b;q)$ with formation of
$\Acc(q)$ in $U_0$. Its data parameters have level zero, its signatures
and folds at most level one. Formation needs height two and adds no
effective level.
In the notation of Section~\ref{sec:calculus}, put $d=i\vee k$,
$s=(i+1)\vee j\vee k$. Only IIR primitives and their equations have to satisfy
$t<h$, where $t$ is the maximum of $s,d$ and the motive level when present.
Let $L$ collect the levels $i$ with $i=d<j$ used by the data family,
introduction, decoding, elimination or the two data equations in either derivation.
Thus $L\subseteq\{0,\ldots,h-2\}$ and $|L|\leq b$.
Data assignment uses reflection only on $L$. In this variant the rules outside ordinary and indexed induction--recursion
may use arbitrarily high finite levels.

\subsection{Choosing the domains}

Take an arbitrary model of $R(h,b)$. We use classical logic and choice
in the metatheory.
We may pass to a countably saturated model preserving all pure sentences.\code{upper-saturation}
Take an ultrapower over a free ultrafilter on $\N$, identifying elements
with the same members. Extensionality and {\L}o\'s's theorem preserve membership
formulas. For a countable finitely satisfiable list of tests on countably many coordinates
with parameters, take representatives of the parameters. At coordinate $r$
choose witnesses to the longest initial segment of length at most $r$ satisfiable
there. Each fixed length is attained or exceeded on a set in the ultrafilter,
giving the required tuple. In particular, for definable sets in the resulting
model $\mathcal V$, with separate parameters allowed at each external $n$,
\begin{equation}\label{upper-cover}
 P_n\subseteq P_{n+1},\qquad F\subseteq\bigcup_{n<\omega}P_n
 \quad\Longrightarrow\quad \exists N<\omega\ (F\subseteq P_N).
\end{equation}
Otherwise realise membership in $F$ and exclusion from every $P_n$. We use this also
for pairs of related arguments.

Apply saturation first to the finite domain requirements of
Section~\ref{sec:domains}. We obtain one prefix $W(h,b)$ followed by
an $\A$-chain $B_0\in B_1\in\cdots$. Requiring a further admissible
domain to contain each $B_n$ is again finitely satisfiable, giving
$B_\infty$. The sequence is external.
Set $(2,0)$ aside for now. The prefix is $\M^a\I^{h-1-a}$, $a=\min(b,h-1)$.
Below $B_0$ we can select nested $D_0,\ldots,D_{h-2}$, each satisfying
$\I$, and at every position in $L$ satisfying $\M$.\code{upper-allocation}
In each $\M$, reflecting a trivial total request puts any parameter
in an admissible member. Reflecting this covering assertion gives an $\I$
member containing any prescribed parameter. Use the available $\I$ suffix
from the top down for unmarked positions. At the highest mark use the
largest remaining $\M$. Recursively place lower marks in the smaller
$\M$ domains, filling ordinary gaps from below by the covering property
inside the next $\M$. If the $\I$ suffix runs out first, the remaining positions
can all take $\M$. Transitivity preserves the inclusions. Thus the cardinality of $L$
suffices for this uniform bound. Fixing the positions can improve it,
as we shall see in Section~\ref{sec:orders}.

\subsection{Tables and internal induction}

Write $w=\omega^{\mathcal V}$. Applications $e\,x$ are partial computations
on $w$. Generate the graphs for combinators, pairing, projections and numerical
tests by internally finite stages. Successive stages use bounded tests on earlier
graphs. Induction gives uniqueness. Collection and union give the graph,
which agrees across domains by uniqueness of finite histories. In particular
\[
 \mathsf S\,a\,b\,x\downarrow z\quad\Longleftrightarrow\quad
 \exists u,v\ (a\,x\downarrow u\ \land\ b\,x\downarrow v\ \land\ u\,v\downarrow z).
\]
From a successful application the left-to-right implication recovers
the body computation under abstraction.\code{upper-machine} Paired environments,
bracket abstraction and delayed self-application give programs independent
of the tables used to prove termination. Function quantifiers below
range over program codes.

A table assigns each valid type code $A$ a partial equivalence relation
(PER) on $w$, written $x\sim_A y$. Valid codes are equivalent when their PERs agree.
A dependent product requires equivalent fibre codes over related inputs.
It relates programs whose applications to every such pair converge to
related results. Sums compare first and then second components. Identity
has sole representative $0$ when the endpoints are related and none otherwise.
All facts, including the auxiliary relations below, are coded by numbers.
Starting with seed $B$, form
\begin{equation}\label{upper-run}
 T_\alpha=B\cup\bigcup_{\xi<\alpha}\Delta(T_\xi).
\end{equation}
For an unassigned type code satisfying its formation and PER tests, $\Delta$
enters the entire PER at once. Assigned codes are left unchanged. Thus
tables increase even with negative tests, and each assigned PER is permanent.
Each auxiliary clause adds its conclusions using only the preceding table.

No external well-foundedness of the internal ordinals is assumed.
A history records additions by ordinal and number.
A bounded formula checks every possible
entry, including absences. Set induction gives compatible unique histories,
collecting verified shorter ones and taking their union before adding a row.
Thus for a seed in an admissible $D$ all stages below
$\theta_D=D\cap\mathrm{Ord}^{\mathcal V}$ exist there. The table at
$\theta_D$ exists in any larger admissible domain containing $D$.\code{upper-export}
Let $H(x,T_\xi)$ be bounded given the history, with parameters in $D$.
If each $x\in w$ passes at some $\xi<\theta_D$, collect the ordinals
with their histories in $D$. Their common strict bound below
$\theta_D$ works simultaneously for persistent tests. For products and
sums we first fix the PER of the domain and then bound the fibre codes over related pairs.
Start level zero empty. Seed each subsequent level with the preceding
table and a fresh universe code relating exactly its equivalent types.

For signature parameters $(u,I,O)$, $u$ classifies field domains, $I$ is
the index type and $O$ the output family. The auxiliary relation on signatures
matches $\iota$ by index and output, $\sigma$ by equivalent domains and
related continuations on related arguments. For $\delta$ also match the
index maps $J,J'$ and compare continuations on all program pairs satisfying
\[
 \forall x,y\ \bigl(x\sim_A y\ \Longrightarrow\ f\,x\sim_{O(Jx)}g\,y\bigr).
\]
Here and below comparisons require convergence. Once the parameter tests
are available, collection over pairs bounds all earlier continuation facts.
This gives closure at an admissible cut. Induction on generation gives
symmetry, transitivity and invariance under equivalent parameters, inserting
a self-related argument at the middle signature. It also proves the fold
laws by applying the corresponding branch to the matched fields and recursive
results. For inherited facts use their generating histories. These inductions
use bounded predicates on numbers with the internal tables as parameters,
even for nonstandard stages. At $s\leq h-2$, collect the index and output codes
before a smaller admissible cut of $D_s$ (the field universe is in the
seed since $i<s$). The next stage can assign the signature type its PER.

\subsection{Which data families require reflection?}

\paragraph{Simultaneous generation.}
For each key consisting of the mode, $I$ and root signature $r$, generate
reached tails, pairs of field tuples at a tail $t$ ending at $z$ (relation
$P_t^z$), and node pairs (relation $N_z$). Omitting $O$ from the key allows
generation before the output family can be interpreted. The program
$r$ can still use the outputs to select further fields.
Start reachability at $r$. An end with index related to $z$ accepts the
terminal tuple (unit, with an additional equality witness in the indexed
case). At an ordinary field prepend related values $x,y$ and continue at
the left branch $B(x)$. At a recursive field prepend $f,g$ subject to
\[
 \forall x,y\ \bigl(x\sim_A y\ \Longrightarrow\ N_{Jx}(f\,x,g\,y)\bigr),
 \qquad t_{\mathrm{next}}=B(\lambda x.\,\mathsf{dec}_r(f\,x)),
\]
where $\mathsf{dec}_r$ follows the fields to the output. Pass this
delayed computation to $B$.
Field steps require a valid domain and propagate reachability. Tuple
generation uses the pair at the next tail without testing reachability.
Put $P_r^z$ into $N_z$ and close the latter under
symmetry, transitivity and transport of the index. These numerical rules
run for all keys, even before the signature has any typing derivation. Collection as above gives closure at admissible cuts.

In a generated closed table assume valid parameters and a self-related
signature $r$. Simultaneous induction shows that reached tails are typed
and that tuples compared at related typed tails and nodes compared at the
root decode to related outputs. Earlier node comparisons supply the
functions for $\delta$. Transitivity uses the intermediate output.

For related roots in one mode with equivalent index types,
generation induction in either direction transfers comparisons
between keys at related tails. Decoding relates the continuations. Even for one key
this identifies tuple relations at related tails. Thus signature
induction gives a PER respecting the index, including when composing
pairs selecting different tails. Hence $P_r^z$ satisfies the extra
node rules. Generation induction gives $N_z\subseteq P_r^z$ and the
root rule gives the converse. Fold $E$ compares these tuples.
Introduction returns its tuple and $F$ computes the output.

The carrier may be assigned from a closed cut when $I$ and every domain
requested by a reached field are already valid there. Call this condition
sufficiency.\code{upper-issue} Its node PER cannot grow later. For the reverse
inclusion induct on later generation, transferring tuples at tails reached
in the earlier table. Domain tests there are fixed, recursive node premises
transfer by induction, and the next tail is again reached there.\code{local-series}
For elimination induct simultaneously on node and tuple comparisons.
The method receives the tuple and the $H$-witness computed by a traversal.
The traversal returns unit at an end, skips an ordinary field and pairs child
hypotheses with the remaining ones at a recursive field. Earlier node
premises justify the child calls. Comparing also with the traversal
given by the mapping fold $M$ validates the judgemental equation
by relating the two results in the motive fibre.\code{upper-computation}
This proof can use a larger internal table containing the motive values.

\paragraph{Finding a sufficient cut.}
At $d\leq h-2$ use \eqref{upper-run} up to $\theta_{D_d}$.
Typedness in the larger table ensures that every actual request is a
code of level $i$. We need sufficiency strictly earlier to assign the
carrier at level $d$. Admissible cuts are cofinal by $\I$, taking the
seed and any prescribed ordinal as parameters.

If $i<d$, collect over the already fixed small universe, bounding all its
codes and $I$ together. For $j\leq d$ we can freeze $I$ and all output fibres at
an earlier stage by collection. Alongside the run generate extra reachable
tails allowing \emph{any} related output functions at a recursive field.
They remain typed, so every domain they request eventually appears.
From each stage a later one contains all domains requested so far, by
collection over this internal relation.\code{upper-spread}
Below $\theta_{D_d}$ collect in $D_d$ verified increasing chains
starting beyond the parameters, for every internal finite length.
Include prefixes. The internal supremum of the minimum endpoints
$b_n$ exists by bounded separation. Include an ordinal if for some
length it lies below every recorded endpoint of that length.
The penultimate stage at a minimum
for $n+1$ is at least $b_n$, so $b_{n+1}>b_n$ and $b_{n+1}$ meets
all requests through $b_n$. At the limit each further field step was
already possible. Since decoded functions qualify, induction includes
all actually reached tails. Take a later admissible cut.

For $i=d<j$ the output table may be unavailable inside $D_d$.
Write $V_\beta$ for the valid codes and $Q_\alpha$ for the requested
domains at the indicated stages. We show that $D_d$ satisfies
\begin{equation}\label{upper-reflection}
 \forall\alpha\ \exists\beta\quad \{I\}\cup Q_\alpha\subseteq V_\beta .
\end{equation}
Quantify over ordinals, supplying both histories existentially for
a bounded test. Externally compare stage $\alpha$ with $T_{\theta_{D_d}}$.
If $\alpha$ lacks a final fact $z$, for each domain code $A$ request
a history containing
$z$ and a valid $I$, requiring that if $A$ is requested there, $A$ is valid.
If $A$ ever becomes valid, wait until then. Otherwise $A$ is never requested.
All replies extend beyond $\alpha$ and retain its requests.
Bounded collection gives a common bound.
If no fact is missing take $\beta=\alpha$.\code{upper-requests}
Reflect \eqref{upper-reflection} with the seed and numerical parameters
to an admissible member by $\M$. Only the two histories enter the test.
Neither the final table nor the choice of $z$ is needed as a parameter.
The histories agree by bounded verification.
Every tail reached at its height appeared earlier, so the reflected
assertion gives sufficiency there.

\paragraph{Locality of the carrier.}
How much of a table fixes $N_z$? Keep the machine and the key fixed.
Suppose that in each of two tables the three relations are closed under
their rules and every fact of the three kinds has an externally
well-founded derivation from the registered type interpretations.
It suffices that both tables register $I$ and every domain requested
at tails reached in the \emph{first} table, giving these codes the same
relations. The reached tails and all $N_z$ then agree. Neither table
need extend the other. Transfer derivations from the second table to the
first, requiring agreement of tuples only at tails reached in the first.
This includes all tails reached in the second, so we can reverse the
argument.\code{local-agreement} An unused ordinary field can acquire
tuples when its domain first becomes valid.\code{local-boundary}
Section~6 of the supplement derives the generation hypothesis from
external histories and explains the separate internal induction used
above for possibly nonstandard stages.

Kahle and Setzer prove that, under their independence condition, the
least relative pre-universe is extensionally unchanged on enlarging
the background~\cite[Sect.~5.2, Lemma~2 in the authors' version]{KS10}.
Dybjer and Setzer restrict matching for a Mahlo operator to families
decoded from its subuniverse and require a well-founded matching
process~\cite[Sects.~6--8 of the authors' version]{DS26}.
Here the restriction concerns carrier generation. Signature comparison
still tests all related output functions. At $i=d<j$ the proof of
sufficiency uses the larger typing table, comparison with the final
stage and Mahlo reflection. Obtaining completion from previously
understood parameters alone and justifying substitution, elimination
and judgemental computation for open signatures on that basis remain
tasks for an extended predicative meaning explanation.

\subsection{The last universe and the exceptional case}

For level $h-1$ use a single seeded run at the heights of $B_n$ and
$B_\infty$, giving $S_n$ and an internal working table $T$.
The universe classifies the external union $S=\bigcup_n S_n$.
For products and sums \eqref{upper-cover} bounds all fibres at one
$S_n$ after fixing the domain. Likewise the parameters of a signature
fit together, including the types classified by its field universe
and the outputs over related indices. Its type can be assigned in
$S_{n+1}$ and read in $T$. For data at $d=h-1$ necessarily $i<d$.
The index and every possible field domain fit in one $S_n$, so typedness
in $T$ gives sufficiency there and assignment in $S_{n+1}$.\code{upper-union}
Even a motive at level $h-1$ takes values in $S$, so $T$ sees the PERs
used in the elimination induction. Open signatures are handled separately
at each pair of related environments.

At $(2,0)$ there is no prefix. Inspection of the required formation
derivations is crucial.\code{upper-dependencies} Here $i=0$.
Introduction and the decoding equation require the extension fold at
$d+1$. Elimination and its equation also require the hypotheses fold at
$d\vee((i\vee\ell)+1)$. Consequently these uses force $d=0$ and data
elimination forces $\ell=0$. Absence of effective levels then forces
$j=0$ for these data. The remaining indexed families with $k=1$ may be
interpreted by the empty identity type between distinct booleans, with
vacuous decoding. The goal is unchanged since its data are small.
Signature folds at level one still have to work.

Take $S_n$ from the empty seed and again form $S$. For each $n$ separately
run above $S_n$, adding $U_0$ classifying $S_n$, up to the height of
$B_{n+1}$, giving $T_n$. These tables need not extend one another.
Externally add $U_0$ classifying $S$ and generate signatures and ordinary
types to closure, keeping node facts fixed. No earlier signature facts
based on this fresh universe are inherited, so external induction on the rules generating
the relation proves the signature folds.

For related signatures with small index and outputs fix these parameters
in $S_c$ by \eqref{upper-cover}. Starting from the empty relation,
at step $r+1$ apply one signature step in $T_{c+r}$. The field universe
grows while admitted domains, index and output fibres retain their PERs.
Thus the approximations increase. For fixed recursive domain and index
maps the $\delta$ test on output functions is now fixed and definable.
Apply \eqref{upper-cover} to these pairs, or related arguments for
$\sigma$, bounding all continuation premises. The union is closed.
External induction on the rules generating the relation puts the pair
in some approximation.
Induction on the approximation puts it in every sufficiently late
$T_n$.\code{upper-late}

Now $S_n$ suffices for both keys since the local $U_0$ classifies every
reached domain. Both carriers enter $S_{n+1}$. For $k>n$ their PERs in
$S_k$ determine node comparisons in $T_k$ by the carrier identity.
Taking the union over these $k$ gives the same comparisons in $S$.
Bound small motive values by \eqref{upper-cover}, over related nodes
then related indices. One table suffices for the method,
both traversals and elimination induction.\code{upper-selection}

\subsection{Returning to the sentence}

In the general case add the universe classifying $S$ to $T$.
Continue both constructions externally with type formation in the underlying type theory,
leaving auxiliary facts fixed. Iteration with unions at limits stabilises
since entries only accumulate in a set. Repeat with fresh universes up
to the finite height required by the remaining rules. Transfer the \emph{closed}
primitive declarations and universally abstracted equations
by permanence of assigned PERs and independence of program
evaluation.\code{upper-lifting} This requires only the empty environment.

Induct on both derivations in the enlarged interpretation, evaluating
open terms in related environments. The two empty environments are
coded by zero. To extend a related pair, require that the next type
give the same PER on both sides and that it relate the new entries.
At $(2,0)$ the transfer of closed rules covers the unchanged declarations and
all permitted primitive equations. For each of the two remaining
declarations, the induction hypothesis for formation of its closed
type supplies the dependent product codes. After four arguments
the family returns the code of $\Id_{\mathbf2}(\mathsf t,\mathsf f)$,
and the decoder returns a constant program on this empty type.
No permitted equation mentions either replacement. In the
constant-substitution rule the substitution premise gives a
convergent map on related environments, and the constant has
the same value in the resulting environment.
Substitution acts by composition, conversion by equality of PERs
and judgemental equality by related convergent results.

Formation in $U_0$ puts $\Acc(q)$ in the first table. The value of the witness is still related to itself by this PER.\code{upper-descent} At $(2,0)$ only the
target need retain its interpretation under the change of primitive
programs. Keep the witness value and
pass from a cut containing the product to a later one also containing
the number interpretation.
Internally every number has a representative. Zero is $(0,0)$ and a
successor is $(1,(g,0))$ with $g\,0$ representing its predecessor.
Comparison identifies exactly representatives of the same number.
Induction on the program, using internal numerical induction for recursion,
gives the graph of $q$ on all such inputs. In the recursion case the
induction statement covers every representative of the given internal number.

In $\mathcal V$ take a progressive set $X\subseteq w$. Even if the smaller
domains lack $X$, generation induction on nodes and tuples in $\mathcal V$
puts every represented accessibility index in $X$.
For each $q(y,x)=0$ a representative of $y$ paired with
the equality witness $0$ supplies a recursive argument. Its earlier node
gives $y\in X$. Progressiveness gives membership for $x$, preserved
by the terminal index comparison. Applying the product inhabitant
to every representative now gives $\WF(q)$, including at nonstandard numbers. This pure sentence
holds in the original model. First-order completeness proves
Lemma~\ref{upper-bound}.
\section{The lower bound at a fixed height}\label{sec:lower}

\begin{lemma}[Realisation with an initial segment of effective levels]\label{lower-main}\code{lower-main}
Let $h\ge2$, $b\ge0$ and $a=\min(b,h-1)$. For every binary primitive recursive program $q$,
\[
 R(h,b)\vdash\WF(q)\quad\Longrightarrow\quad \front(h,a;q).
\]
One displayed derivation of a closed inhabitant of $\Acc(q)$ uses only effective levels $i<a$. No linearity of $\prec_q$ is assumed.
\end{lemma}

Work from the innermost domain outwards. The cost depends on how we
obtain the widths of lists for collection. For $\I$
one parameter supplies the initial widths. For $\M$ a list must answer
requests arising from the very lists under construction. Changing the interpretation of
predicates at fixed height adds any finite number of $\A$'s. For instance, at $(h,b)=(3,1)$ the
construction for $\M\I\A\A$ uses zero as its effective level, ordinary trees at level one
and two further changes of interpretation.

\subsection{A bounded counterexample and classical inference}\label{lower-clash}

Replace the total tables of Section~\ref{sec:domains} by a test $D_q(o,G)$
on the number set $o$ and one graph per program occurrence. Check every
record for a numerical input and output and a justification. Basic operations
give their values directly, composition cites the intermediate records,
and primitive recursion cites either a base record or a record of the same
graph at the predecessor together with the step record. Missing inputs
are allowed. Let $\mathrm{TI}(o,G_q,X)$ say that if $X$ is a subset
of $o$ progressive for the recorded root edges $(y,x,0)$, it contains $o$. Put
\[
 \mathcal B_q(o,G,X)=D_q(o,G)\land\neg\mathrm{TI}(o,G_q,X).
\]
To apply $\WF(q)$ we need total tables on this very $o$.
In an extensional $\KP$ model construct them by external induction on
the program. For recursion, suppose the base and step graphs are given.
A trace is a set in which every numerical record is justified either
by the base graph or by a predecessor record in that set and the step
graph. Internal induction on the first argument gives a trace for each
input by adjoining one record at a time. The same induction, comparing
two traces, gives uniqueness of the output. Bounded collection over
input tuples now bounds the traces needed. By bounded separation on the
set of numerical tuples, retain the records occurring in a valid trace
within this bound. This gives the required total graph.

Compare the records of $D_q$ with these tables by program induction.
At a recursion use internal number induction again, with the other
arguments arbitrary. The preceding record agrees by number induction
and the step record by program induction. This covers nonstandard inputs.
Thus each recorded edge belongs to the relation defined by the complete
computation graph. If all predecessors of a point in this relation lie
in $X$, so do the recorded predecessors, and progressiveness applies. By first-order completeness
$\KP$ proves that $\WF(q)$ excludes $\mathcal B_q$.\code{lower-partial}
This completes the model argument in this direction. Cut the resulting implication against the given proof.
Keep the resulting finite ambient $\KP$ list $J$ and
one common tail length $n$. Shorter requests use the inner part of the chain.

Each world $w$ has names $N_w$ with a distinguished element and stopping
condition $S_w$. Arrows transport names functorially and preserve stopping.
We call $P^\perp$ the denial of $P$, namely its negation relative to
the stopping condition. Take persistent atoms stable under double denial. Use pointwise conjunction and
\[
 \begin{aligned}
 P^\perp(w,\rho)&=\forall(f:w\to v)\,[P(v,f\rho)\to S_v],\\
 (\forall x\,P)(w,\rho)&=\forall(f:w\to v)\,\forall x\in N_v\,P(v,x,f\rho),\\
 \exists x\,P&=(\forall x\,P^\perp)^\perp,\qquad
 P\lor Q=(P^\perp\land Q^\perp)^\perp .
 \end{aligned}
\]
A reading is stable if its double denial implies it. All readings are stable. For the universal, a denied instance denies the whole.
To eliminate existence into a stable conclusion, pass to a future denying
the conclusion and derive stopping at every further world with a witness.
This also justifies dropping outer domains.

Where the closed axioms hold, simultaneous denial of a derivable sequent
gives stopping.\code{lower-sound} Induct on the derivation at arbitrary
future worlds and assignments. Dual formulas read as denials by stability.
This gives identity. Structural rules transport denials, using the
distinguished name for unused variables. Under denial of the other formulas
a premise gives its head by stability. For cut obtain opposite heads, for
conjunction both heads, for disjunction use both denials. For a universal
take any future name. For an existential, test the indicated instance.
Even with arbitrary cuts, only the bounded counterexample has to travel
through the domain constructions.

\subsection{Trees and open judgements at the highest available level}\label{lower-trees}

All term constructions are sections commuting judgementally with
substitution. For example, to reindex $f\,t$ at the top level write it by
$\eta,\beta$ as $u[(1,t)]$ with $u=f[p]\,v$ at the last variable.
Compare $(1,t)\sigma\equiv(\sigma,t[\sigma])\equiv(\sigma p,v)(1,t[\sigma])$,
converting at each composite along the given substitution equation for
the codomain. Its typing in the extended context suffices, avoiding
$U_h:U_{h+1}$.\code{lower-application}

For $i+2\le h$ ordinary $W$-trees in $U_i$ use trivial output.
Outside $(2,0)$ we also need trees with labels $A:U_j$ and branches
$B:A\to U_j$ for $1\le j<h$, including $j=h-1$.\code{lower-tree}
Use only signature elimination at that level. In $S=\sig_0(A,B)$
read off at $\delta(d,e,f)$ the fields
\[
 d:U_0,\quad e:d\to A,\quad f:L\to S,\qquad L=\prod_{r:d} B(e r).
\]
A single fold returns this triple. Its result type
$\sum_{d:U_0}\sum_{e:d\to A}((\prod_{r:d}B(e r))\to S)$
belongs to $U_j$ since $j\ge1$.
At other tags take empty $d$ and a constant continuation.
Pair $s:S$ with a certificate $v$
giving $\sum_{r:d}(B(e r)\to L)$ at \emph{every finite path endpoint}.
A path uses a stream $N\to S$, an initial identity and a length, with
an edge and an identity to the next entry at each earlier index.
The root certificate selects $r,g$, giving label $e r$ and for each $b$
a child with signature $f(g b)$ and certificate restricted by prefixing
that edge. Thus induction on $(s,v)$ follows by folding on $s$ with
motive $\prod_v P(s,v)$, specialising the hypotheses at $g b$.
An empty $d$ excludes the other cases. For $P$ valued in $U_\ell$
with $\ell<h$, the product over certificates lies in $U_{j\vee\ell}$.
The fold therefore requires height at most $(j\vee\ell)+1\le h$, even at
$j=h-1$. Its result is a term in the specified type. Folding to obtain
a code in $U_j$ itself would require one more level.

For a node labelled $a$ take $d=\mathbf1_0$, $e$ constant at $a$,
and select a child by evaluation at $\star_0$. The certificate at length
zero sends $b$ to the constant function at $b$. At successor length
use the corresponding child's certificate on the tail. Prefixing puts
the old initial identity on the first edge and uses reflexivity at the
new start. Removing the edge therefore recovers even the proof argument.
The zero test with transport along number reconstruction and function
$\eta$ gives judgemental computation of label, children and iteration on constructed
nodes. For a variable tree apply induction to equality of the iterated
values before and after rebuilding the root. In the recursive case both
compute by the same method on the exposed children. This gives an internal
identity of values without requiring an identity of whole trees.

To eliminate $\Id_{\mathbf2}(\mathsf t,\mathsf f)$ into $D$ at height
two with effective level zero, take the ordinary signature
$\delta(\mathbf1_0,\lambda v.\,\iota(v(\star_0)))$ with output type $D$.
Transport $\star_0$ in the Boolean family with values $\mathbf1_0$ and
the carrier $Y:U_0$, then decode.\code{lower-paid}
At $h\ge3$ use index $\mathbf1_1$, constant output type $D$ and
$\delta(\mathbf1_0,\lambda u.\star_1,\lambda v.\iota(\star_1,v(\star_0)))$.
Transport $\star_1$ into the fibre in $U_1$ and decode. The Boolean
case returning a type needs level two, but branching at zero with data
at one costs no effective level.\code{lower-empty}

\subsection{Transporting a bounded assertion}\label{lower-transport}

By a site in the object theory we mean a system of positions $P:U_i$, advance $p\le t$ and stopping
$S(t)$ in $U_i$. Worlds are open points, arrows substitutions followed
by advances. For a type-valued row $R$, abstraction at generic arguments
identifies denial with inhabitance of
\[
 R^\perp(p)=\prod_{t:P}((p\le t)\to R(t)\to S(t)).
 \qquad \mathcal D R=R^{\perp\perp}.
\]
A name $x$ is a tree with children $x_u$ indexed by an arity $A_x$,
visible under stable guards $G_x(u)$. With the stable connectives put
\[
 \begin{aligned}
 x\simeq y\ \Longleftrightarrow\
 &(\forall u:A_x\ (G_x(u)\to\exists v:A_y\ (G_y(v)\land x_u\simeq y_v)))\\
 {}\land{}&(\forall v:A_y\ (G_y(v)\to\exists u:A_x\ (G_x(u)\land x_u\simeq y_v))),\\
 x\in y\ \Longleftrightarrow\
 &\exists v:A_y\ (G_y(v)\land x\simeq y_v).
 \end{aligned}
\]
Recurse on the first tree, keeping its child first in both comparisons.
Match each child to itself for reflexivity, reverse matches for symmetry,
and induct on the middle tree for transitivity, eliminating the two
matches through one middle child into a stable goal. This gives
extensionality and substitution. Bounded quantifiers thus use visible
children. Pair bounds use two true guards, union bounds list grandchildren,
and separation strengthens the guards by its matrix.

Outside $(2,0)$ step $i$ uses small arities and rows in $U_i$ and
names in $U_{i+1}$. Having verified the current tests, list copies
of all names with true guards in a new name $d$. Each copy has precisely
the copied children. Matching preserves both atoms, $d$ is transitive,
and at every future point a quantifier restricted to $d$ ranges up to
equality over copies. Formula induction therefore relativises the tests.
For an incoming bounded $B(\rho)$ and domain test $H$ carry forward
\[
 B(\rho')\land H(d)\land\bigwedge_j\rho'_j\in d .
\]
Carry the last domain as a parameter to get actual membership at the
next step. Bounded existential introduction incorporates earlier tests.
Each step proves an implication. If every receiving point
with these data stops, the source stops. Thus steps compose without
choosing a chain of points.

\subsection{The common construction for \texorpdfstring{$\M$}{M} and \texorpdfstring{$\I$}{I}}\label{lower-refinement}

A cover is a small row $U$ with $\mathcal D U$ everywhere. We call a site
equipped with a small family of covers a field. A projection $\pi:D\to P$ preserves
advance, pulls stopping back to stopping and carries the prescribed
covers. Refinement is allowed if each hit (a witness at a point)
yields an original hit. A return gives
points over old points up to mutual advance and reflects stopping there.

Read an atom $R$ as $\mathcal D(R\circ\pi)$. To preserve a small product
of stable rows $R_u$ impose the cover
\[
 \Big(\prod_u R_u\Big)+\Big(\sum_u R_u^\perp\Big).
\]
Denial of both sides gives each factor by stability at a generic $u$,
hence the product by abstraction. After projection, given all the
readings, the second alternative stops. This proves preservation of
products, and the singleton split gives preservation of denial.

Use guard trees with nodes $\forall u\,\neg(R_u\land G_u)$, where
$R_u$ is a projected atom and $G_u$ a child. They express truth, atoms,
denial and small conjunctions. Both guards and the type $C$ of names
with such guards fit in $U_{i+1}$. Matching now returns a guard code,
as does any bounded formula. Write $[G]_\pi$ for evaluation after reindexing the atomic data along $\pi$.
For each tree register a small family of covers so that on every
further projection $\tau$ we have
\[
 [G]_{\pi\tau}\ \longleftrightarrow\ \mathcal D([G]_\pi\circ\tau).
\]
At atoms take the raw pullback
$U=R\circ\pi$ and add the split $U+U^\perp$, dense even before
stabilisation. The right hand side rules out the negative alternative.
A witness to $U$ gives the left hand side. The converse follows by persistence.
At nodes sum the children's families and add the operation splits.
Thus we can quote incoming guards and preserve one bounded test by
registering its code.

An outer position has a field $D$ over the base, an anchor there,
an increasing condition $H$ requiring projection above the anchor,
and a question $f$ assigning a guard to each $y:C$. Advance permits
further projection, later anchor, stronger condition and pointwise
enlargement of $f$ under all further readings. Stopping means that
\emph{after every projection} to $D$ one can extend with return and
give a list $L:\sum_{J:U_i}(J\to C)$ such that on every projection
to this extension
\[
 H\land\operatorname{Ref}(f,L)\ \longrightarrow S,\qquad
 \operatorname{Ref}(f,L)=\forall y\in L\ \neg[f(y)] .
\]
This is a reply. The quantifier over the list ranges over its index type $J$,
which need not be finite. Repetitions are allowed. A local witness for $G$ gives $H\to[G]$ on all
further projections. Outer forcing is double denial of local witnessing
in the outer order. A local witness at one candidate for $f$ stops
by a singleton reply. Initially take the cone above the given point
and $f$ constantly false. Testing at the identity and using the return
recovers original stopping. A registered test true at the given point
has a local witness throughout this cone. The position records fit
in $U_{i+1}$.

\begin{lemma}[Simultaneous replies]\label{lower-replies}
Suppose a family $(H_u,f_u)_{u:J}$, $J:U_i$, admits replies after
every substitution, at every index and over every field projecting
to $D$. One extension with return and one list work for all indices,
even after further substitutions. Outer forcing commutes with
denial and products of these widths.
\end{lemma}
\begin{proof}
Take as generic variables the task, field, projection and evidence of
validity. A reply there gives terms for a transition, usable by
substitution even at fields obtained later. Iterate along finite
strings of tasks starting at $D$. Sum all reply lists over strings
and next indices. Strings are small, field records one level higher.
At an effective level a recursive field supplies the previous record.
At a positive level $i$ outside the chosen initial segment recode the small iteration tree by the
signature construction at $j=i$, retaining the original label and
children at each node. Its fold can return the large record. When zero is
ordinary we have $h\ge3$ and can eliminate into level one.\code{lower-iterate}

Take pairs of a stage and a point of its field. Advance uses compatible
stage projections carrying the later point above the earlier. Return at
the empty stage. Impose covers requiring each task to be reached and,
for each stage point and prescribed cover there, either denial of reaching
the point or a projection witnessing reach and a hit. Appending a task
with its return proves the first cover. Once a point is reached, pulling
its cover across the witnessing projection proves the second.

In any subsequent test use the first cover. At a hit, pair test points
with points of the reached stage related by a witnessing projection
up to mutual advance. Use stopping of the test coordinate. Every advance
there lifts by composing the comparison of stages and taking the image
point. Thus denial commutes with this pullback by lifting and reflection
of stopping, and so do fresh readings by induction. The two routes to
$D$ agree up to mutual advance. Covers of the second coordinate may
now be registered on the pairs. Indeed denial of later hits rules out
the hit alternative of the second cover, while the witnessed reach
rules out the other. Restrict refusal to the designated sublist and
apply its reply along this second projection. Density discharges the hit.

We will use the following removal argument. Suppose a
guard is denied externally but follows under $H$ from refusal of a list.
Register that refusal, add it to $H$, invoke denial and join the resulting
reply to the list. Refusal of the joint list gives fresh refusal of the
first part, hence double denial of the pulled back refusal by registration.
Whenever this pullback holds, the second part gives stopping. This
proves stopping on every test.

If both a guard and its coded negative are denied, register and impose
the guard. Refusing the reply yields its negative, so removal applies.
Conversely incompatible witnesses stop by the empty list. For each
forced factor enlarge $f$ by disjoining that factor at every candidate.
A local witness stops the enlargement by a singleton, hence forcing
supplies replies. Combine them. Under refusal of $f$ on the joint list,
denying any factor stops, giving all factors by stability. Removal gives
the forced product, whose converse follows by specialisation.
\end{proof}

\subsection{The positions that require induction--recursion}\label{lower-inherit}

\paragraph{The collection argument.}
For a forced total bounded relation $P(y,x)$ enlarge the question at $x$ to
\[
 Q_x(y)=f(y)\lor\ulcorner P(y,x)\urcorner .
\]
Totality gives stopping there, since a local witness to any answer
gives a singleton reply. For collection on $d$ take $x=d_t$ and use
$\neg G_d(t)\lor P(y,d_t)$ in place of the matrix. This has a stable
answer without deciding visibility. Apply Lemma~\ref{lower-replies}
over $A_d$. Under refusal of $f$ on the joint list, denying all listed
answers to one task refuses its enlarged question and stops. Hence one
name listing the replies bounds the answers. Its bounded assertion is a
guard, so removal applies. Inside a domain we must secure membership
of this \emph{bound itself}.

\paragraph{Effective levels $i<a$.}
Given parameters and totality for the reflection matrix, work after
an arbitrary projection. Generate a small address type $W:U_i$ decoding
widths, names, guards and fields. Use their product in $U_{i+1}$ with
defaults in unused components. Compile finitely many commands by Boolean
choice, $\sigma$ for small arguments, $\delta$ for a prior address or
a family at a decoded width, and $\iota$ for the result. The decoder
equation closes the range under each command. Abstracting at a generic
index and using $\eta$ handles families.\code{lower-closure}

Include parameters, children, guards, the elementary set operations,
infinity, list names, dependent sums, strings and operations for the
specified matrices. Crucially, after decoding a field and input use
the reply to $Q_x$ with the \emph{current} $f$ at a generic valid
projection. Maps and evidence of preservation and return between
decoded fields are small. Store the extension and list, and give
another command for the entry at any index of that same list. Include
the simultaneous field for decoded stages with their projection and
cover evidence. Thus the reply command can be used again on newly
generated inputs.

Repeat the reply construction internally on addressed fields and names
with their actual maps. The stopping test is small. The input arity,
strings of tasks, reply widths and their dependent sums now have
addresses, so the joint list has addressed entries and its name belongs
to the range. A test on the reply field itself suffices after registering
refusal there, since fresh refusal later gives double denial of the
pulled back refusal and the condition persists.
To see that the anchor carries an old cover, suppose every later anchor
hit stops. Combine these replies over triples of a field
point, evidence of $H$ and a projected hit, taking the projected point
as anchor and its cone as condition. These widths are included among
the commands. Under joint refusal every hit stops, so density gives stopping.
The same argument for atomic hits identifies the internal guard reading
with the projected reading.

List all decoded names as $z$, using $W$ externally as width without
requiring an address for $W$. Internal collection gives bounds in $z$.
Under $H$ each addressed $x$ has a stable $Q_x$-answer in $z$, since
denial refutes its registered reply. Register these assertions. On $z$, refusal
of $f$ now yields the original totality in $z$. Closure gives
transitivity, the parameters and the remaining tests. Denial of every
such witness therefore stops by removal.\code{lower-reflect}
Of the tests in Proposition~\ref{prop:tests}, this proves $R$. The reflected domain
satisfies the seven sentences, using the tagged matrix for collection.

\paragraph{Levels $a\le i\le h-2$.}
For $\I$ fix the field after receiving $x$. Enumerate its subtree
addresses by summing the children's lists and adjoining a root.
Register their guards. As basic widths $A_l$ take the arities,
address and guard indices, numbers, elementary finite types, points,
advance proofs, cover indices and hits, and registered guard values.
Ordinary trees decode by
\[
 |\operatorname{leaf}(l)|=A_l,\qquad
 |\operatorname{node}(l,g)|=\sum_{u:A_l}|g(u)|.
\]
The target $U_i:U_{i+1}$ is available by the same recoding as for
task strings. At positive $i$ the recoding itself returns a tree at
level $i$ and signature elimination gives the displayed equations.
For sums over decoded widths use a node at leaves, recurse at nodes
and reassociate. The map onto the desired sum has a section up to
internal identity, enough for transporting refusal.\code{lower-width}

At these widths build small guard trees over registered atoms,
then small names over those guards. Expanding into $C$ includes $x$ up to
equality. Rebuild at each address with leaf codes for the arity
and the recorded guards, matching each visible child in both directions.
For two expansions recurse on the first small tree with the second
arbitrary. Both matching clauses use the hypothesis at the same pair
of children. Thus small bounded formulas read correctly on expansions.

Use inner positions $(p,H,f)$ on the fixed field with a guard condition
and a question on small names. Read $R$ there by an actual list $L$
such that at every $t\ge p$,
$H(t)\land\operatorname{Ref}(f,L)(t)\to R(t)$. Use $R=S$ for stopping.
Lists for opposite readings join to witness stopping. If the reading
of $R$ is denied, strengthen $H$ by $R$. The empty list now gives $R$,
so denial supplies a stopping list which in the old condition witnesses
$R^\perp$. For a product take the list at a generic index and flatten
by the section above. This proves the guard laws.
The triple argument still applies and collection gives a small list
name. Listing all expansions gives a single $z$ before varying the
points. At every point it satisfies
\[
 x\in z\land I_S(z)\land\operatorname{Ext}^{z}
\]
with the seven sentences of Proposition~\ref{prop:tests}. Register this
bounded assertion, retaining the return, to get
a local witness on all further projections. If existence were denied,
composing returns would give stopping replies after every test.\code{lower-ordinary}

\subsection{Arbitrarily many admissible domains at fixed height}\label{lower-shelf}

Between successive $\M$ or $\I$ steps take the outer positions at
level $i+1$ as the next small site. At $j=h-1$ we must copy the current
domain at the same level and verify a fresh finite fragment on new names.
For $(2,0)$ we adapt this construction to level zero below.

\paragraph{Widths.}
Using default elements take a product $C:U_j$ with split projections onto old names,
previous centres when present, and Booleans. Use
\[
 D=(N\to\mathbf2)\to C,\qquad I:D\to U_{j-1},\qquad
 A_I=\sum_{d:D}I(d).
\]
For an old small arity use a constant fibre. For a previous width
pull its fibre back along the split projection onto previous centres.
With unit fibre we can range over the whole old name type.
Encode two centres by selecting on the first bit and feeding the tail
to the selected centre. Given projections $d_0,d_1$ take the fibre
$\sum_{u:I(d_0)}J(d_0,u)(d_1)$. Prefixing bits and using $\eta$
recovers both centres, giving a split map onto the dependent sum.

\paragraph{Extending the language.}
Take as letters the old stable rows for guards, membership and the
subformulas of the required sentences and bounded assertion on arbitrary
old arguments. There are finitely many environment types. To combine
two letters take a Boolean tag $b$ and a pair of environments with
default values. Selecting the type of a row by Boolean elimination
could exceed the height bound. For rows $R,T$ use instead
\[
 (\Id_{\mathbf2}(\mathsf t,b)\to R)\times
 (\Id_{\mathbf2}(b,\mathsf f)\to T).
\]
At either tag use reflexivity for the selected factor and empty
elimination for the other. This gives both implications at level $j$.
That suffices even when the selected type and its encoding are not
judgementally equal.

Form trees of letters and composites $\neg\bigwedge_u t_u$ at widths
$A_I$. Adjoin two countable columns to the old point, streams of assertions
and denials extended by prefixing entries. Close a position by these rules.
\begin{enumerate}
\item Close if at every later old point its signed letters imply stopping.
\item For an asserted composite require closure with each child denied
in turn. For a denied composite require closure with one child asserted.
\item For an old implication $\bigwedge_u a_u\to a$ valid above the
point require closure with $a$ asserted and with each $a_u$ denied.
\end{enumerate}
Represent closure by a tree of positions certified at every finite path
endpoint to apply a rule to the image of its children. Restriction to
subtrees gives induction. Conversely abstract the premise tree at a
generic slot, adjoining a singleton for any extra premise. Transport
along the section equations verifies the rule at the root. Nonempty
paths use the premise certificates. This realises even the indexed
rule without choosing a family of proofs externally.

Write $\mathcal C(r)$ for closure and $r\pm t$ for adjoining a signed occurrence.
The following cut is admissible.\code{lower-cut}
\[
 \mathcal C(r+t)\land \mathcal C(r-t)\ \Longrightarrow\ \mathcal C(r).
\]
Induct on $t$, then successively on the two closures, allowing extension
of the remaining columns and advance of the old point. Commute a side
rule by weakening the opposite closure to each premise. To recognise
the added occurrence split its stream index at zero and transport along
the occurrence identity. A terminal test ignores composites. For two
terminal tests the positive one denies the added letter under the
remaining assumptions, so the negative one stops. At principal rules
on $t=\neg\bigwedge_u t_u$ first remove the retained copy of $t$ in
each premise by the inner inductions. For every $u$ this leaves
$\mathcal C(r-t_u)$, and for some $v$ it leaves $\mathcal C(r+t_v)$. Cut on $t_v$.

On columns of letters alone, closure implies the terminal test by
induction. In the implication rule the negative premises give each
$a_u$ by stability, hence $a$, and the positive premise stops.
Initial columns repeat truth and falsity respectively, so closure
returns old stopping. Read $t$ by $\mathcal C(r-t)$. Opposite occurrences close
by formula induction, matching opposite children. Thus denial reads
as $\mathcal C(r+t)$ by advancing to $r+t$ and conversely by cut. For a composite,
$\mathcal C(r+t)$ means all $\mathcal C(r-t_u)$. Use the positive rule in one direction.
Conversely weaken to $r-t_u$ and cut on $t$, using the negative rule
and the clash on $t_u$. This proves the connective law.

The implication rule transfers a recorded meet and its projections.
For quantification use a split map onto old names. Finite implications
between signed letters transfer by terminal closure under the hypotheses
and opposite conclusion, followed by cuts. In particular recorded
denials transfer. Induction on the recorded formulas and copying with
quoted guards now give relativisation to the copied domain.\code{lower-same}

\paragraph{Collection on the new names.}
Adjoin an assignment $\gamma$ of a guard to each new name, initially
true, ordered by strengthening. Lift rows, including stopping, by
\[
 R^+(p,\gamma)\quad\Longleftrightarrow\quad
 \exists L\quad p\Vdash((\forall y\in L\ \gamma(y))\to R)
\]
with an actual list of allowed width and implication at all later points.
Flatten lists at a generic index for products. Join lists for opposite
readings for stopping. Conversely if $R^+$ is denied, strengthen every
$\gamma(y)$ by the represented $R$. A singleton now witnesses $R^+$.
The resulting stopping list witnesses $(R^\perp)^+$ since any later
$R$ restores its strengthened premise.

For a child with guard $g$ and required answer $P(y)$ take
$\gamma'(y)=\gamma(y)\land g\land\neg P(y)$. Singletons give lifted $g$
and denial of each answer. Totality yields lifted stopping. Under the
old list premise and $g$, denying all answers on that stopping list
restores the strengthened premise and stops. This gives stable existence
on the list.\code{lower-challenge} Flatten over children for one bound.
For set induction represent the given formula directly as a row with
products over the new name type. Tree induction with positions and
parameters free proves the instance. These products exist at level $j$
even though the whole new name type need not be an allowed list width.
At the initial assignment lifted stopping returns stopping. Thus each
change copies the previous tests and validates the next finite list,
ending with $J$. The number of changes is external.

\subsection{Starting the proof and recovering the program}\label{lower-start}

Start at a free $s:N$. Positions are numbers. An advance $s\leadsto t$
is a finite path down $\prec_q$, possibly empty. From \eqref{eq:program}
take $D_{S_q}(t)$ for stopping. Taking children proves persistence. Put
\[
 F_x(s)=\prod_{t:N}(s\leadsto t)\to(x\leadsto t)\to D_{S_q}(t).
\]
Over the edges $y\prec_q x$ the product of the $F_y$ has the same
truth value as this stable row. Prefix an edge for one direction. Conversely split the
second path. At positive length use the first edge. At length zero
$t=x$. Form the accessibility node, applying each predecessor factor to
$s\leadsto x\leadsto y$ and the empty path at $y$.

For paths of given length iterate the predecessor operation on
$N\to U_0$. At $h\ge3$ use ordinary number elimination. At height two
with effective level zero, given $O:U_1$, $z:O$, $l:N\to O\to O$ take a
small carrier with decoder $e$ and commands
\[
 e(b)\equiv z,\qquad e(c(n,v))\equiv l(n,e(v)).
\]
Use an ordinary field for $n$ and a unit recursive field for $v$.
Small recursion $r(0)\equiv b$, $r(n+1)\equiv c(n,r(n))$ makes $e(r(n))$
the required open iteration at $O=N\to U_0$.

At $(2,0)$ start the tail directly in $U_0$ with small trees.
Paths use a stream $N\to N$, length, endpoint identities and edge
checks below the length. Replace $I(d)$ by $\Id_{\mathbf2}(m(d),\mathsf t)$
for a Boolean mask. At a paired centre test the first mask. On success
feed the proof to the dependent second test, otherwise return false.
Case analysis identifies success with a pair of successes up to identity.
Indeed on paths from $\mathsf t$ to a varying bit take constant reflexivity
at $\mathsf t$ and the identity map at $\mathsf f$. Based induction
makes this endomap pointwise equal to the identity, so all loops
at $\mathsf t$ equal reflexivity. At $\mathsf f$ only elimination into
a small type is needed. Thus first success proofs agree and after transport
so do second ones. This suffices to restrict refusal to a sublist.

With a split projection $p:D\to N$, test $q(p(d),x)=0$. Every edge
has a preimage via the section, even after substitution. Before forming names record $F_x$, its denial and its
product law. At $s$ the denial of $F_s$ holds since at each reachable
$t$ its two path arguments can be filled. Transfer this denial as a
positive letter. Thus proving $F_s$ in the new interpretation yields
stopping and returns $D_{S_q}(s)$.\code{lower-ground}

List the finite ordinals $\widehat x$ for $o$, the same entries guarded
by $F_x$ for $X$, and numerical tuples with computed output for the
graphs. The program equations give $D_q$. In the recursion case split
the open argument at zero or successor under a stable goal. Given
$\widehat x\in X$, to prove $F_x$ compare the indices of equal numeral
names under denial of the goal. Either strict order would give a self-member
by substitution, since each smaller ordinal occurs in the larger.
Tree induction excludes this. A match with a visible child would make
that child a self-member. In the equality
case transport the guard. Conversely use entry $x$. For progress reduce
a member of $o$ to a listed numeral by stability. Every actual edge
occurs in the root graph, so the premise gives each predecessor factor
and the product law gives progress.\code{lower-return}

\begin{proof}[Proof of Lemma~\ref{lower-main}]
At any future denying induction we have $\mathcal B_q$, with Infinity
witnessed by $o$ using zero and successor. Outside $(2,0)$ apply the
$a$ effective and $h-1-a$ ordinary steps, copying the last domain at
fixed height. When $n=0$ this last change already verifies $J$.
Otherwise verify the seven sentences at the receiving point and copy
that domain. Repeat until the $n$th such copy, then verify $J$.
At $(2,0)$ use the admissible construction alone, taking at least one
domain. The final diagram satisfies the chain and $J$, hence stops.
Returning stopping proves induction by stability, giving $\widehat s\in X$
and $F_s$. The two empty paths, or the transferred denial in the
exceptional case, yield $D_{S_q}(s)$. Abstract over $s$.
Each step below the top universe has $i+2\le h$. Effective uses occur only at $i<a$, including the auxiliary decoders when $h=2$ and
$a=1$. The term therefore meets both bounds for the same $q$.
\end{proof}
\section{Strictness and the cost of a proof}\label{sec:orders}

We separate theories by a single primitive recursive order at
each step. The weaker theory proves induction up to each specified
standard point. Proving induction on the whole order requires handling proofs
whose lengths can be nonstandard in a model of that theory.

\subsection{An order built from proofs}

Take $S=\KP+C$ for a membership sentence $C$, or
$S=F_m=\bigcup_n\Th(\M^m\A^n)$ with $m\ge1$, or $S=\E$.
In the unions each proof uses just one finite stage. Write $G(i)$
for the existence of a table as defined below, expressing at standard $i$ the chain
$\M^m\A^i$ or $\M^{i+1}$ respectively.

Put $p(x,y)=(x+y)(x+y+1)/2+y+1$ and $[x,y,z]=p(x,p(y,z))$.
Use finite Horn rules for computations, proofs and syntax checks.
With bound $b$ search for $h,V<b$ and let the bit of $V$ at
$p(i,z)$ record whether row $i$ contains fact $z$ for $i,z<h$.
Require the target and justify each marked fact by a rule with
arguments below $h$ and premises in earlier rows.
We specify the pairing by
$p(0,0)=1$, $p(x+1,0)=p(0,x)+1$ and $p(x,y+1)=p(x+1,y)+1$.
We use two bounded checks.\code{check}\code{issuer}

\begin{itemize}
\item $D(k,u,y,x)$ checks that program number $k$ outputs zero at $(y,x)$, with bound $u$ and target $[k,p(y,p(x,0)),0]$.
\item $H_S(k,d)$ checks a proof with bound $d$. Let $L(k)$ assert
that for every number domain and total positive injective pairing
satisfying the recursion equations for $p$, some set of numbers
closed under the computation rules validates induction along the relation
given by its zero-output entries for $k$. For $\KP+C$ check an $S$ proof of $L(\bar k)$. For a union find $i<d$ and check a $\KP$ proof of
$G(\bar i)\to L(\bar k)$. Bars denote variables guarded by numeral
descriptions, also checked within $d$.
\end{itemize}

On standard numbers, if $q$ compiles to $k$,
$Q_k(y,x)\equiv\exists u\in\omega\,D(k,u,y,x)$ means $y\prec_q x$.
A finite computation fits some bound, and row induction verifies it.
In any $\KP$ model row induction puts every checked edge in every
closed set, even on nonstandard inputs. For fixed $q$ each closed
set contains its graph by induction on subprograms and numerical
induction at recursion. Requiring agreement on the correct arities
of these finitely many subprograms and auxiliary operations gives
bounded conditions preserved by the rules. Separation thus gives a
closed set exact at $q$, so $\WF(q)$ implies $L(\bar k)$.
Consequently $S\vdash\WF(q)$ implies that for all sufficiently
large standard $d$ we have $H_S(k,d)$, discharging the finite stage by
$G(\bar i)$ if needed. Conversely standard success gives
$S\vdash L(\bar k)$ since $S$ supplies that stage.\code{graph}\code{values}

Decode triples by unique decomposition below the code. Define edges
with predecessors on the left. Only the second rule requires
$\ell=[k,d,0]$.
\[
 \begin{aligned}
 {[\ell,x,0]}&\mathrel{R}[\ell,x,t] &&(t>0),\\
 {[\ell,y,s]}&\mathrel{R}[\ell,x,t] &&
 (H_S(k,d),\ \exists u<s\,D(k,u,y,x)).
 \end{aligned}
\]
Thus computation witnesses remain unbounded at fixed proof bound.
In a valid walk $[n,h,V]$ the bits of $V$ select in each row
$0,\ldots,n$ exactly one vertex below $h$. Each successive vertex
is an $R$-predecessor of the previous one. Compare walks numerically at the first difference, placing
proper extensions before prefixes. Compare copies by code. Invalid
codes come first in numerical order. On $\N$ this gives a primitive recursive
strict linear order $W_S$.\code{walk}

Suppose each accepted column supplies induction for $Q_k$.
For an $R$-progressive set, separate in each column the $x$ with
all $[\ell,x,t]$ in the set. Given this for the $Q_k$-predecessors,
progressiveness gives row zero, then every row. Apply the
assumed induction. Other columns need only these two steps, and
unparsed vertices have no predecessors.

For a progressive set on walks first handle invalid codes by numerical
induction. Induct on the last vertex of a prefix to prove that all
walks extending it, including copies, belong to the set if all walks
smaller at a first difference within it do. This property quantifies
over codes and admits bounded separation. Induct numerically on the
next vertex, applying the outer hypothesis there, then on the codes
of copies. Numerical induction on the first vertex finishes.
\code{induction}\code{rows}

Fix a standard $n$. Disable the second rule for $\ell\ge n$.
In any model of $S$, retained proof checks have standard
$k,d<\ell<n$. Induction from $L(\bar k)$ descends to the subrelation
$Q_k$ by row induction, even for nonstandard computation bounds.
Thus $S$ certifies the modified order by completeness.

Comparisons agree on pairs from the \emph{original} closed segment
through $n$. Invalid codes stay invalid. If $n$ is invalid only these
occur. Otherwise each valid walk in the segment starts no higher
than the first vertex of $n$, hence below the number $n$. If there are edges, all vertices have the first vertex's column
by induction on position, and the column number is smaller still. Thus the original open and
closed restrictions, with outside points isolated, are subrelations
of the modified order in every model. Both are certified in $S$.
The identity embedding of the segment need not have initial image.
\code{pieces}

In the classical metatheory assume every strict linear order certified
by $S$ is well founded.
By the comparison each point of $W_S$ lies in a well-founded segment
and has rank below $o(S)$. Conversely take a certified linear order
and its accepted column. Send $x$ to the least valid walk ending at
$[\ell,x,0]$. Singletons exist. For $y\prec_q x$ use $D(k,u,y,x)$
to append $[\ell,y,u+1]$ and $[\ell,y,0]$. The image
of $y$ lies at or below this extension. This embeds the order, proving
$\type(W_S)=o(S)$.\code{value}

Even an arbitrary certified relation has a strictly increasing rank
function into some $\alpha<o(S)$. Within a finite stage proving its
induction, use the corresponding single column. Justify induction
there as above and add a vertex above it. The walk argument still certifies the resulting linear order.
Use the ranks of the least walks as above, taking $\alpha$ to be
the rank of the least walk ending at the added vertex. In particular $S$ cannot certify
$W_S$.\code{rank}\code{order}

\subsection{Handling all columns at once}

Work in an arbitrary model of the stronger theory. An internal
proof may contain nonstandard formula codes. Moreover, a progressive
set may be missing from the domain interpreting that proof.

For the first issue fix an admissible $d$. Say a formula holds at an
assignment in $d$ if the pair occurs in some valid graph in the
ambient model. Each entry requires the atomic test or appropriate
entries for its immediate subformulas. A universal requires every
extension by an element of $d$. Validity is bounded and preserved
by unions. Bounded collection over $d$, filtering out invalid graphs
and taking the union, gives the converse universal clause. Induct
on proof rows with simultaneous assertions for lookup, substitution,
duality and sequent validity at all assignments. Duality handles
cut. Ambient induction restricted to $d$ gives set induction.
For bounded codes require evaluation records in $d$ for the true
sign at each assignment. At a bounded universal collect the records
in $d$ as in Section~\ref{sec:domains}. This handles separation and
collection even for internal codes. The numeral guards now give
in $d$ the assertion $L(k)$, provided in the union case that $d$ sees $G(i)$.
\code{truth}\code{proof}

Take an admissible $a\in d$. The number set and $Q_k$ agree in
$a,d$ and the ambient model by uniqueness of arithmetic records.
In $d$ the closed set given by $L(k)$ supplies induction for $Q_k$.
It need not belong to $a$. Put $\theta=a\cap\mathrm{Ord}\in d$.
In $d$ form the increasing stages
\[
 X_\alpha=\{x\in\omega\mid
   \exists\beta<\alpha\ \forall y\in\omega\
     (Q_k(y,x)\to y\in X_\beta)\},\qquad \alpha\le\theta .
\]
Stage tables have bounded verification. Collect earlier tables,
filter, unite by uniqueness and append one row. In $a$ this gives the same
stages below $\theta$. If all predecessors of $x$ lie in
$X_\theta$, each lies in an earlier stage since $\theta$ is a limit.
Collect witnessing tables and indices in $a$ over the predecessor
set. The union of the successors of the indices bounds them below $\theta$.
Thus $X_\theta$ is progressive, so in $d$ it equals $\omega$.
Ambient induction puts every stage into any ambient progressive set.
The argument also transfers induction for any fixed program.
\code{closure}

The assertion $G(i)$ asks for a set containing a domain $d$ and a
valid table with row $(d,i)$. Each row $(u,j)$ requires for every
$l\in j$ a row $(v,l)$ with $v\in u$. For $F_m$ each domain is
admissible and each zero row ends an $\M^m$ chain. For $\E$ each
domain is Mahlo and contains its index. Standard chains give such
tables by transitivity and are recovered by following predecessors.

At internal numerical indices, prove by induction on $j$ for all
tables that in $u$ for each $l\in j$ we have $G(l)$. The chosen $v$ sees
the earlier assertions by induction. In $u$ unite all valid tables
belonging to $v$. Validity is bounded, and old rows retain their
witnesses. Append $(v,l)$ and package the result with $v$. Thus
the domain at $i+1$ can interpret the proof at $i$, with its member
at $i$ available for transfer.\code{prepare}

Put $P_m=\Th(\M^m)$. Inside the last Mahlo domain of $P_{m+1}$,
start the $F_m$ table with the preceding chain. At each successor
reflect a trivial request to get an admissible containing the previous
table and last domain. Append the new row. Numerical induction and
bounded collection over $\omega$ supply a set bounding witnesses for
all internal indices. This verifies every column there. Transfer
once more for the fixed walk order to obtain $P_{m+1}\vdash\WF(W_{F_m})$.\code{covered}

Define $\KP\Pi_3$ by adjoining to $\KP$ the scheme \eqref{eq:reflect}
with $T_B(p)$ replaced throughout by
$\forall x\,\exists y\,\forall z\,D(z,y,x,p)$ for bounded $D$.
A vacuous last quantifier recovers two-block reflection.
Take the universal test $B$ of Proposition~\ref{prop:tests}.
Let $C(x,p)$ say that $x$ passes the admissibility test, contains
$p$ and satisfies $T_B^x(p)$. Apply three-block reflection with
the seven tests and an arbitrary extra parameter to
\[
 \forall p\,\exists x\,\forall y\,(\neg B(y,x,p)\lor C(x,p)).
\]
Indeed, for a total request use two-block reflection, otherwise a
counterexample. In the resulting domain totality applied at
the chosen $x$ supplies a $y$, forcing $C(x,p)$. We thus have Mahlo domains above
any parameter. Build the tables for $\E$ as before, including the
index at each step from zero on. This gives
$\KP\Pi_3\vdash\WF(W_{\E})$.\code{whole-order}

In classical set theory with choice the hereditarily countable sets
model $\KP\Pi_3$. For reflection close the parameters and $\omega$
under elements and chosen witnesses on finite tuples in countably many
steps to obtain a countable transitive elementary substructure.
The ambient model of hereditarily countable sets contains every
external subset of $\N$, including the accessible points. This gives
actual well-foundedness for its certified orders and those of the
theories compared below it. For arbitrary $C$ reliability remains
a hypothesis.\code{hc}

\subsection{Reading off the spectrum}

Let $D(w)=\bigcup_n\Th(w\A^n)$ and
$B_b=\bigcup_n\Th(\M^b\I^n)$. By the finite comparison $B_b$
gives exactly the program tests obtainable with count bound $b$
at some height. One further $\I$ supplies any finite admissible tail.
Conversely take an empty tail at sufficient height. For $b=0$ the
jump from $\varepsilon$ to $\I^2$ covers length one too.\code{unlimited}

Write inequalities for ordinals. Each upward step also preserves
all $\WF(q)$ consequences. For $w=\M^b\I^j\ne\varepsilon$ we have
\[
 \Th(w)<D(w)<\Th(w\I),\qquad B_b<P_{b+1},\qquad \E<\KP\Pi_3 .
\]
Indeed, admissibles $a\in d$ with $d$ satisfying a pure additional
sentence $C$ suffice to certify $W_{\KP+C}$. Its rank bound in
the certifying theory gives strictness. For the first step take the
last domain of $w$ and the next admissible. The chain tests are bounded there. For the second, interpolate
the sentence asserting $w$ and that every set belongs to an admissible.
It supplies all standard tails, and the final $\I$ models it and
contains an admissible. This also gives $D(\varepsilon)<\Th(\I)$
using just the covering assertion.\code{mixed-rise}\code{mixed-next}\code{placement}

Inside the last Mahlo domain of $P_{b+1}$ trivial reflection gives
that covering assertion. Reflect it with any parameter and, for
$b>0$, the preceding chain's top. This supplies an $\I$ above both.
As before build tables whose rows are $\I$ domains containing their
indices and each carrying a chain of $b$ Mahlo domains, possibly
different chains. One sentence asserts a set bounding table witnesses
for every internal index. Induction and collection prove it inside
the last Mahlo domain. Reading off standard indices gives all of
$B_b$, so $P_{b+1}$ certifies the interpolating theory's order.
For $\E$ use $W_{\E}$.\code{pack}\code{separate-b}\code{whole-order}

This proves Theorem~\ref{thm:lex}. At fixed $a$ each step adds an
$\I$ except for the initial jump. Any larger count after truncation
supplies $P_{a+1}$. Reverse implication on every program would
reverse the ordinal inequality.\code{mixed-lex}\code{first-cell}
In particular
\[
 \KPM<P_1<F_1<B_1<P_2<\E<\KP\Pi_3 .
\]
For the first step, Proposition~\ref{prop:tests} gives over $\KP$ a
single reflection instance presenting $\KPM$. A Mahlo domain
satisfies it and contains an admissible.

The marked-domain theory $\mathrm{KPM}^{+}_{\mathrm{loc}}$ in the supplement
agrees on membership sentences with the cell $(2,1)$, namely $F_1$.
Marks are admissibles comparable by membership or equality. The ambient
theory retains full set induction and bounded collection in the expanded
language.
For every finite list of bounded tests allowing both positive and
negative occurrences of the marking predicate, and every external
natural number $n$, there is a single marked domain $d$ reflecting each
test on the list, with a chain of $n$ further marked domains above $d$.
The domain may depend on the list and on $n$. There is no axiom requiring
every set to belong to a marked domain. The matrices have no extra bound naming $d$.
Packing parameters with the witness forces their presence in the
reflected domain. Conversely, to obtain comparable marks we replace
domains by stages of one hierarchy generated by finite admissibility
operations. Collecting earlier stage records transports reflection to the images.
This specifies the convention used in comparing with
Setzer~\cite{S08}. The original logical framework is a separate
question.\code{first-gap}\code{marks}

\subsection{The least cost for a single program}

Given $\GI\vdash\Acc(q)$, minimise first the count $b$, then the
height $s$. At height $s$
at most $s-1$ levels can be effective, so the first feasible key is $(b,s)$. By Theorem~\ref{thm:lex},
\[
 J(h,c;q)\quad\Longleftrightarrow\quad
 b\le c\ \land\ \big(s\le h\ \lor\ (b<c\land b+2\le h)\big).
\]
Indeed $\min(c,h-1)>b$ precisely when $c>b$ and $h\ge b+2$.
When the minimum equals $b$ one needs $h\ge s$. The minimal pairs in the product
order (count, height) are $(b,s)$ and, if $s>b+2$, $(b+1,b+2)$.
\code{region}\code{optimum}

At a minimal pair $(c,h)$ every qualifying proof has height $h$
and uses exactly levels $0,\ldots,c-1$. For each effective $i$
the allocation in Section~\ref{sec:upper} needs above the $c$ Mahlo domains
at most $h-2-i$ recursively inaccessible domains. Indeed the highest
effective position is at least $i$ and lower gaps can be filled
inside the next Mahlo domain. The lower interpretation at count $c$ then gives
height at most $c+1+(h-2-i)$. Minimality forces $i<c$
and excludes a missing level below $c$.\code{position-upper}\code{pattern}

Whenever $s\ge\max(2,b+1)$, a well-order realises $(b,s)$.
Use the natural order at the bottom. Otherwise take the exact order
for $\Th(W(s,b))$. Adding one more admissible domain suffices to prove it well founded.
At the same count every smaller feasible height gives a proof-theoretic
ordinal below this order type by the comparison with one more $\I$.
For smaller counts, possible when $b>0$, use $B_{b-1}<P_b$.

For $s=b+2+r$ one more effective level saves exactly $r$ units of height.
For $2\le h\le b+1$ height alone implies the count bound. For $h\ge b+2$
take $s=h+1$. The proofs at $(b,s)$ and $(b+1,b+2)$ meet the two
bounds separately, while no single proof meets both.
\code{witness}\code{saving}\code{simultaneous}

\paragraph{Two accessibility proofs for one program.}
Take $S=\Th(\M\I^4)$, and let $q$ be the program for $W_S$.
In this example we can see both the saving and the obstruction
on a single order. We claim that
\[
     J(6,1;q),\qquad J(3,2;q),\qquad \neg J(5,1;q).
\]
For the first assertion, one admissible domain above the chain
suffices to verify $W_S$. It is available in $R(6,1)$.
For the second, $R(3,2)$ starts with two recursively Mahlo domains.
The last one contains the shorter chains needed for any fixed
number of recursively inaccessible domains above the first.
In particular it supplies the chain just used, including its final
admissible domain. Both applications of the lower bound give a term
at exactly the same closed type.

For the third assertion the direction of the comparison matters.
The upper bound would give a proof of $\WF(q)$ in
$R(5,1)=D(\M\I^3)$. But the next-domain inequality gives
\[
      o(D(\M\I^3)) < o(\Th(\M\I^4)) = \type(W_S).
\]
Since $W_S$ really is a well-order, a proof in $D(\M\I^3)$
would put its type among the ordinals in the supremum on the left.
This rules out every attempt to combine height at most five with
count at most one, irrespective of the shape of the proposed term.
In fact, even an arbitrary height with count zero fails by $B_0<P_1$.
Thus the two minimal pairs, written in the order (count, height),
are $(1,6)$ and $(2,3)$.

\paragraph{The cost of initial segments.}
Finally in $W_{\E}$ choose the point of rank $o(P_{b+1})$.
From that point on, the strict initial segment below each endpoint has at least this order type.
Both restrictions have proofs at each standard endpoint. Count $b$
would put the restriction in $B_b$, hence in a finite stage, giving
ranks below $o(B_b)<o(P_{b+1})$. The rank bound for relations presented by arbitrary certified programs
matters here because the program isolates outside points.
\code{expense}
\section{What the formalisation establishes}\label{sec:verification}

\paragraph{The object judgements.}
The theorem is about finite proofs in two specified calculi. In the
Lean development, a primitive recursive program is a single object
indexed by its arity. On the type-theoretic side we give its closed
type and ask for a derivation of a term at that type. On the set-theoretic
side we give its sentence and ask for a derivation in a sequent calculus.
Both implications concern the same program $q$. We restrict to actual
well-orders only when comparing order types.\code{both-programs}

There are two distinct questions about syntax. Section~\ref{sec:calculus}
compares displayed proofs with the equational presentation. There is
also a calculus obtained by dropping annotations from the raw terms.
Erasure sends a typed proof to an unannotated proof. In the reverse
direction on closed program tests one may interpret an unannotated
derivation in the set theory and apply the lower bound. This produces
a term at the required type, with no guarantee that its erasure is the
given term. The finite resource measures in this paper refer to the
displayed derivations.\code{unlabelled}

\paragraph{An independent way to read the statement.}
One can also state the comparison without referring to a calculus
of set-theoretic proofs. Fix the height and the bound on effective
levels, with $h\ge 2$. Take any extensional model of $\KP$, with no
assumption that its membership relation is externally well founded.
Require a chain for each of the words $W(h,b)\A^n$. Here $n$ runs
over the ordinary natural numbers outside the model. The assertion
to be checked in every such model is induction along $q$ for all
subsets of its natural numbers \emph{represented by sets of the model}.
Taking all external subsets would change the assertion.

On the internal number domain, consider an interpretation of all
primitive recursive programs satisfying their defining equations.
Require the graph of each program on numerical tuples to be represented
by a set in the model.
The graph requirement is essential. On nonstandard inputs the recursion
equations alone do not justify an external induction on the argument.
For a fixed program, $\KP$ constructs the graphs of its subprograms.
For primitive recursion it collects the finite computation sequences,
where finiteness is internal to the model. Two proposed graphs agree
by set induction on the internal argument. This gives existence and
uniqueness on the specified tuples, without imposing any condition on
the other elements of the representing sets. Consequently quantifying
over all such interpretations gives precisely the sentence of
Section~\ref{sec:domains}. In each such model the finite test for a letter
characterises the corresponding property of a transitive domain. Soundness and completeness now give the desired
equivalence with provability. With the bounds removed one requires a
chain of recursively Mahlo domains for each external finite length.

The standalone statement in \texttt{Challenge.lean} fixes the inference
rules, the two counts and the model test. It also defines
\texttt{LevelTests.tables}, the types and equations of the annotated
primitives, and \texttt{LevelTests.target}, the translation of a program
into a closed accessibility type. The proofs of \texttt{tables\_eq}
and \texttt{target\_eq} in \texttt{Solution.lean} check these definitions
against the proof library. Identifying the calculus still requires reading
both definitions against Section~\ref{sec:calculus}. The statement about
well-orders separating the model tests mentions neither definition.
Its proof uses the classification for the specified calculus.

\paragraph{Consistency.}
The program constantly zero is useful precisely because its relation
is ill founded. In $\KP$ the empty subset of $\omega$ is progressive for
that relation, so a proof of its induction yields a contradiction.
Conversely an empty sequent gives the induction sentence. On the type
side elimination on accessibility along the loop yields an inhabitant
of $\Id_{\mathbf2}(\mathsf t,\mathsf f)$. Given such an identity,
Boolean elimination into types and transport produce an inhabitant
of any of the program tests. This proves the consistency assertion of
Theorem~\ref{thm:whole} in the metatheory.\code{consistency-loop}

\paragraph{Proof checking and mathematical assumptions.}
The formalisation uses Lean 4.36.0. The \href{https://github.com/BedrockInstitute/IIR/tree/iir-2027-01-03}{companion repository}{} lists the declarations. Links marked [Lean] lead to the corresponding source lines.
The \href{https://github.com/BedrockInstitute/IIR/blob/iir-2027-01-03/paper/pdf/supplement.en.pdf}{supplement} gives the finite tests, the marking argument, the proof
checks for the exact orders and the locality argument for carriers.
For the bounds, it is important to follow the definitions of both tests
and to check the axioms used transitively. A type-correct implication
between two unspecified proof predicates would give little assurance
that they present the intended theories.

The comparisons use the classical metatheory of Lean, allowing
propositional extensionality, quotient soundness and classical choice.
Choice enters in particular through the model constructions and
completeness. The direct proof from $\E$ to unrestricted type theory
uses only the first two of these principles.\code{direct}
We retain this argument separately from the derivation by finite
classification. No such principles are added to the object rules.
The identification of the printed specification with the formal
one calls for mathematical review even after checking the proofs.

\paragraph{Extent of the result.}
For the unrestricted comparison on erased syntax we also give
two maps on finite certificates. Each rejects an invalid input.
On success it searches for a checked proof on the other side for
the same $q$. The comparison guarantees termination in both
directions.\code{upwards}\code{downwards} The search need not return
the same proof on a round trip. We give no primitive recursive bound. A structural transformation and a reduction formalisable
in primitive recursive arithmetic remain open. We have not proved
arithmetic conservativity or mutual interpretability.

Dybjer and Setzer conjecture that the $\omega$th admissible ordinal above
a recursively Mahlo ordinal suffices to construct a model of general
IIRD~\cite[long version, \S8]{DS06}. Their logical framework distinguishes
\textsf{set}, \textsf{stype} and \textsf{type}. Section~7 of their paper
treats elimination for operator codes as an additional rule.
Our hierarchy allows repeated use of induction--recursion at independently
chosen universe levels. Relating those rules to the original ones and
bounding a set containing an entire interpretation of the latter are
separate tasks. The present theorems do not settle that conjecture.
Likewise an application to a proof assistant requires an interpretation
of the fragment in use. Universe polymorphism, a termination checker,
cumulativity and cubical operations are outside this calculation.
The exact orders of Section~\ref{sec:orders} are given by programs.
Identifying their order types in an existing system of collapsing functions
would give an additional form of ordinal analysis.

\paragraph{Research and use of AI.}
Peter Zhang posed the problem and directed the research. \mbox{OpenAI} Codex
agents developed and compared proof strategies, wrote the Lean
formalisation, searched the literature and drafted the text. Separate
agent runs checked the correspondence between statements and proofs
and tested the build. These checks leave the identification of the
formal systems with their intended mathematical readings open to
scrutiny. Comments on the mathematics or the formalisation are
welcome on the \href{https://github.com/BedrockInstitute/IIR/issues}{project issue tracker}.

\end{document}